\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,enumitem,etoolbox}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{font=\upshape}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\def\Ind#1#2{#1\setbox0=\hbox{$#1x$}\kern\wd0\hbox to 0pt{\hss$#1\mid$\hss}%
  \lower.9\ht0\hbox to 0pt{\hss$#1\smile$\hss}\kern\wd0}
\def\Notind#1#2{#1\setbox0=\hbox{$#1x$}\kern\wd0\hbox to 0pt{\mathchardef\nn=12854\hss$#1\nn$\kern1.4\wd0\hss}%
  \hbox to 0pt{\hss$#1\mid$\hss}\lower.9\ht0\hbox to 0pt{\hss$#1\smile$\hss}\kern\wd0}
\newcommand{\ind}{\mathrel{\mathpalette\Ind{}}}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase}{}{}{}
\makeatother
\author[Y. Ishida and K. Takeuchi]{Contributed by Yawara Ishida and Kota Takeuchi}

\newcommand{\M}{\mathfrak{C}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\Lin}{Lin}
\DeclareMathOperator{\err}{err}
\DeclareMathOperator{\tp}{tp}

\title{Simplicity and the strict order property in NTP$_2$ theories}
\date{Version 5, 1 January 2027}

\begin{document}

\begin{abstract}
Simple theories have neither the tree property of the second kind (TP$_2$) nor the strict order property (SOP), and it was open whether the converse is true. We construct a complete theory that has neither of the two properties, but is not simple. The elements of its models carry a random linear order, and every formula uses only finitely many approximations to its distribution. For $n\ge3$, a theory has $\mathrm{SOP}_n$ if some definable directed graph on tuples has an infinite forward chain, but no closed walk of length $n$. We show for every $n\ge3$ that a theory without TP$_2$ is simple if and only if it does not have $\mathrm{SOP}_n$. The case $n=3$ was known. So for theories without TP$_2$ the properties $\mathrm{SOP}_n$ with $n\ge3$ are equivalent to each other, and strictly weaker than SOP. Artem Chernikov has also proved both theorems.
\end{abstract}

\maketitle

\noindent\textbf{About this paper.} This paper is part of a project on open problems in model theory \cite{OpenProblems}. AI agents found its results and proofs and wrote most of the text. Other AI agents reviewed the proofs in two ways, independently of each other: one reconstructed them from the statements of the theorems and, where needed, of intermediate lemmas, and another tried to refute them. People were involved, but no human expert has checked the proofs, and there may be mistakes. Those who make this paper public do not claim to have discovered its results or proofs, and they claim no priority. Please keep this in mind when you cite it.

\section{Introduction}\label{sec:intro}

\subsection{The question}\label{sub:question}

Shelah characterized the stable theories by two forbidden patterns: a complete first-order theory is stable if and only if it has neither the \emph{independence property} nor the \emph{strict order property} \cite[Theorem II.4.7]{She90}. The first pattern consists of a formula $\varphi(x;y)$ and parameters $a_0,a_1,\dots$ such that the formulas $\varphi(x;a_i)$ can be true and false in every combination. The second one is an infinite strictly increasing chain of sets that are defined by one formula with different parameters. For example, the random graph has the first pattern, and dense linear orders have the second.

\emph{Simple} theories form a larger class, which contains the theory of the random graph. They are the theories without the \emph{tree property}. A formula has this property if its instances can be arranged in a tree in which every node has infinitely many successors, such that the instances along every infinite branch have a common solution, but for some fixed $k$ no $k$ instances at different successors of the same node have one. In a dense linear order we obtain such a tree from intervals, because every interval contains infinitely many disjoint smaller ones. Is there a similar characterization of simple theories?

One pattern that does not occur in simple theories is the \emph{tree property of the second kind}, or TP$_2$. It is an array of instances of a formula with infinitely many rows and columns. For some fixed $k$ no $k$ instances in one row have a common solution, but if we choose one instance in each row, then the chosen instances have one. Theories without this pattern are called NTP$_2$. All theories without the independence property are NTP$_2$, for example the theory of dense linear orders. So a second condition must exclude orders. Simple theories do not have the strict order property: they are NSOP.

\begin{question}\label{q:main}
Is every theory that is NTP$_2$ and NSOP simple? If not, which condition on orders characterizes simplicity for NTP$_2$ theories?
\end{question}

Shelah \cite{She96} introduced a hierarchy of conditions that can take the place of NSOP. Let $\varphi(x;y)$ be a formula in which $x$ and $y$ are tuples of the same length. An \emph{infinite forward chain} for $\varphi$ consists of tuples $a_0,a_1,\dots$ such that $\varphi(a_i;a_j)$ holds for all $i<j$. A \emph{closed walk} of length $n$ for $\varphi$ consists of tuples $c_0,\dots,c_{n-1}$, possibly with repetitions, such that $\varphi(c_i;c_{i+1})$ holds for all $i<n-1$ and $\varphi(c_{n-1};c_0)$ holds, too. For $n\ge3$ the formula has the \emph{$n$-strong order property} $\mathrm{SOP}_n$ if it has an infinite forward chain, but no closed walk of length $n$. We write SOP for the strict order property. The strict inclusion between sets that are defined by instances of one formula is a strict partial order, which has no closed walks. So every theory satisfies
\[
\text{SOP}\,\Longrightarrow\,\cdots\,\Longrightarrow\,\mathrm{SOP}_{n+1}\,\Longrightarrow\,\mathrm{SOP}_n\,\Longrightarrow\,\cdots\,\Longrightarrow\,\mathrm{SOP}_3\,\Longrightarrow\,\text{not simple};
\]
see \cite[Claims 2.6 and 2.7]{She96} and \cite[Definition 3.14]{Ch}. We say that a theory is $\mathrm{NSOP}_n$ if it does not have $\mathrm{SOP}_n$. So for NTP$_2$ theories we have
\begin{equation}\label{eq:inclusions}
\text{simple}\ \subseteq\ \mathrm{NSOP}_3\ \subseteq\ \mathrm{NSOP}_4\ \subseteq\ \cdots\ \subseteq\ \mathrm{NSOP}.
\end{equation}
Without the assumption NTP$_2$ the classes $\mathrm{NSOP}_n$ are different from each other and from NSOP \cite[Claims 2.3 and 2.8]{She96}. For NTP$_2$ theories Chernikov asked whether the classes $\mathrm{NSOP}_n$ are different \cite[Problem 3.16]{Ch}, and in a talk in 2015 also whether a theory that is NTP$_2$ and NSOP can fail to be simple \cite[slide 15]{ChS}. Mutchnik states the problem whether the inclusions in \eqref{eq:inclusions} are strict \cite[Problem 1.2]{Mu}, and also discusses whether the NTP$_2$ theories in $\mathrm{NSOP}_n$ are exactly the simple ones \cite[p.~3]{Mu1}.

\subsection{The results}\label{sub:results}

We show that only the last inclusion in \eqref{eq:inclusions} is strict.

\begin{theorem}\label{thm:A}
There is a complete theory in a countable language that has quantifier elimination and is NTP$_2$ and NSOP, but not simple.
\end{theorem}

\begin{theorem}\label{thm:B}
Let $T$ be a complete NTP$_2$ theory, and let $n\ge3$. Then $T$ is simple if and only if it is $\mathrm{NSOP}_n$.
\end{theorem}

\emph{The work of Chernikov.} Artem Chernikov, who had asked both questions, has also proved both theorems \cite{CSOP}. These proofs are written in the proof assistant Lean.

For Theorem~\ref{thm:A} the two proofs have the same main ideas: linear orders are chosen at random, the language sees only approximations to their distribution, and unary functions mark where larger errors are allowed. For Theorem~\ref{thm:B} Chernikov proves more: an NTP$_2$ theory is not simple if and only if the instances of some countable partial type $p(x;Y)$, with a single variable $x$, define strictly increasing chains of sets of every order type. Finitely many formulas that approximate $p$ give $\mathrm{SOP}_n$ for a given $n$. We compare the proofs further in Subsection~\ref{sub:ideas}. Chernikov's work also goes further than this paper. If a theory is NTP$_2$ and NSOP, but not simple, then it has an array like those for TP$_2$ in which the formula may depend on the row, already for a single variable $x$. So every \emph{strong} theory that is NSOP is simple, because strong theories do not have such arrays. And the theory of Chernikov's example has explicit axioms and is decidable.

So for NTP$_2$ theories we have
\[
\text{simple}\ =\ \mathrm{NSOP}_3\ =\ \mathrm{NSOP}_4\ =\ \cdots\ \subsetneq\ \mathrm{NSOP}.
\]
For example, an NTP$_2$ theory without $\mathrm{SOP}_{100}$ is simple, but an NTP$_2$ theory without the strict order property need not be simple. How do the two theorems fit together? If an NTP$_2$ theory is not simple, then Theorem~\ref{thm:B} gives for each $n\ge3$ a formula with an infinite forward chain and without closed walks of length $n$. The strict order property would give a single formula of this kind for all $n$. In our example for Theorem~\ref{thm:A} there is no such formula. Every formula with an infinite forward chain has closed walks of all lengths $n\ge n_0$, and here $n_0$ depends only on the formula and not on the parameters in it (Proposition~\ref{prop:average}). We do not know whether there is such a formula in another theory that is NTP$_2$ and NSOP (Question~\ref{q:one}).

Theorem~\ref{thm:A} remains true for a language with a single binary relation symbol if we do not ask for quantifier elimination (Corollary~\ref{cor:binary}). It also answers a question of Bailetti in the negative: an NSOP theory can have $\mathrm{SOP}_3$ and omit a certain pattern that is stronger than TP$_2$ (Subsection~\ref{sub:bailetti}). Chernikov's work contains both statements, too.

\subsection{What was known}\label{sub:known-before}

Here we describe earlier work.

\emph{Theorem~\ref{thm:A}.} Shelah suggests an example of a theory that is NTP$_2$ and NSOP, but not simple, in \cite[Exercise III.7.12]{She90}. Chernikov remarks that it does not seem to work \cite[p.~11]{Ch}, and Conant notes that there are no known examples \cite[Section 6.2]{Co}; see also \cite{Map}. For some classes of theories it was shown that NTP$_2$ implies simplicity. Conant proved this for the generalized Urysohn spaces of all \emph{Urysohn monoids}, that is, of all countable distance monoids for which the theory of this space has quantifier elimination \cite[Theorem 6.10]{Co}. Mutchnik proved it for theories with an independence relation over models that has the four properties listed at the beginning of \cite[Section 3]{Mu} and satisfies the generalized freedom axiom and the relative Kim's lemma \cite[Corollary 3.26]{Mu}.

\emph{Theorem~\ref{thm:B}.} For $n=3$ the theorem follows from two known results. An NTP$_2$ theory that is not simple has a property of trees that is called $\mathrm{SOP}_2$ (it is not the case $n=2$ of the definition above), by a theorem of Shelah \cite[Theorem III.7.11]{She90}; see \cite[Theorem 5.9]{KKS} for the proof and a discussion. In a preprint of 2026 Chernikov proved that every theory with $\mathrm{SOP}_2$ has $\mathrm{SOP}_3$ \cite[Theorem 3.2]{Ch2}. Our proof treats all $n\ge3$ in the same way, and it does not use these two results. In \cite{CSOP} Chernikov proves the theorem for all $n\ge1$, where $\mathrm{SOP}_1$ and $\mathrm{SOP}_2$ are defined by binary trees, and also for theories that are not complete.

For all $n$ there were conditional results. Mutchnik formulated a hypothesis on weak embeddings, that is, injective homomorphisms, of finite directed graphs into infinite ones \cite[Hypothesis 4.1]{Mu2}. Under this hypothesis the classes $\mathrm{NSOP}_n$ with $n\ge3$ are equal for NTP$_2$ theories \cite[Theorem 4.4]{Mu2}, and by a theorem of Bailetti even for the theories in a larger class, which is called $\mathrm{NPM}^{(2)}$ \cite[Hypothesis 6.2 and Theorem 6.3]{Ba}; see Subsection~\ref{sub:bailetti}. Theorem~\ref{thm:B} would also follow from the conjecture that NTP$_2$ theories have \emph{dependent dividing}: if a type over a model divides over an elementary submodel, then a formula without the independence property witnesses this \cite[Definition 4.13]{Ch}. But this conjecture even implies that all theories that are NTP$_2$ and NSOP are simple \cite[pp.~3--4, footnote 3]{Mu3}, and so it is false by Theorem~\ref{thm:A}. For simple theories it is equivalent to the stable forking conjecture \cite[p.~16]{Ch}, which Freitag and Mutchnik refuted \cite[Theorem 1.3]{FM}.

\emph{What Theorem~\ref{thm:B} uses.} We use theorems of Chernikov and Kaplan \cite{CK}, of Kaplan and Simon \cite{KS} and of Simon \cite{Si} about forking in NTP$_2$ theories, and the theorem that NTP$_2$ theories are \emph{resilient} (Fact~\ref{fact:ntp2}). Ben Yaacov and Chernikov asked whether the last statement is true \cite[Question 4.14]{BYC}, and Chernikov proved it recently \cite{Res}, in the same manuscript as Theorem~\ref{thm:B}. So our proof of Theorem~\ref{thm:B} uses a part of the same work. The proof of this part is public in the proof assistant Lean, and Appendix~\ref{sec:resilience} is a mathematical exposition of it.

\subsection{The ideas of the proofs}\label{sub:ideas}

\emph{Theorem~\ref{thm:A}.} We choose a linear order on a set at random. For three points $x,y,z$ the relations $x<y$, $y<z$ and $z<x$ never hold at the same time. So their probabilities add up to at most $2$, and they cannot all be greater than $\frac23$. Hence the relation ``$x<y$ with probability greater than $\frac23$'' has no closed walk of length $3$. But it can have an infinite forward chain, for example if the order is not random at all. By nested intervals this gives the tree property.

Why is there no definable strict partial order with an infinite chain? The reason is that we can mix distributions. Suppose that a formula defines such an order on tuples, and let $a,b,c$ be members of an indiscernible chain, in this order. We choose at random, with weights $t$ and $1-t$, between two distributions. In the first one $a,b,c$ are members of a chain in this order, and in the second one $b,c,a$ are. So the distribution on $(b,c)$ does not depend on $t$, and the pairs $(a,b)$ and $(a,c)$ have the same distribution for every~$t$. The formula sees only approximations to a distribution, which we call \emph{labels}, and different labels can be accurate for the same distribution. We keep the substructures generated by $a$ and by $(b,c)$, so that $b$ remains below $c$, and we choose all remaining labels on their union to be accurate. For $t=1$ some choice puts $a$ below $b$, and for $t=0$ some choice does not. Each of the two kinds of choices is possible for a closed set of numbers $t$. These two sets cover $[0,1]$, and so they meet. For a common $t$ one choice puts $a$ below $b$, and \emph{another} choice does not. We use the first choice for $(a,b)$ and the second one for $(a,c)$. This is possible, because the pairs have the same distribution, and the choices concern different tuples of elements. So $a$ is below $b$ and $b$ is below $c$, but $a$ is not below $c$. This contradicts transitivity.

For NTP$_2$ we compare two numbers. In an array with $m$ mutually indiscernible rows there are $2^m$ ways to choose one of two columns in every row. The distribution of the order on the chosen elements does not depend on this choice, and there are only polynomially many ways to insert a tuple of fixed length into the order. So the choice can change the probability of an event by a given positive amount only in boundedly many rows (Lemma~\ref{lem:signs}).

The difficulty is to obtain a complete first-order theory in which this works. Even the existence of an element with two prescribed approximate relations to given elements can depend on whether an exact probability reaches a certain bound, and finitely many approximate values cannot decide this. We solve this problem in Section~\ref{sec:extension}: we allow slightly larger errors for certain tuples, and we mark these tuples by unary functions. Unary functions also mark where a bound for the errors is relaxed in Chernikov's construction of a simple theory without elimination of hyperimaginaries \cite{Ch3} and in Chernikov's proof of Theorem~\ref{thm:A} \cite{CSOP}. Also in the latter NSOP follows from a mixture of two distributions, and NTP$_2$ from a comparison of two numbers as above. The relations of the language and the axioms are different.

\emph{Theorem~\ref{thm:B}.} We start with a tree that shows the tree property for $\varphi(x;y)$. We choose a branch of this tree and solutions of its finite initial segments together, one step after the other. In each step infinitely many successors of the last node have parameters of the same type over all earlier parameters and solutions, and we go on to one of them. Since the instances of $\varphi$ at these successors are $k$-inconsistent, the instance at the new node \emph{$k$-divides} over the earlier parameters and solutions. (For a branch that is fixed in advance this can fail.) For fixed $k$, $k$-dividing can be tested by first-order conditions, and so it is not lost when we pass to an indiscernible sequence.

Now we fix one parameter $b$ of this sequence. The formula $\varphi(x;b)$ divides over the part of the sequence before $b$, but it is satisfied by the solutions that belong to the part after $b$. So $b$ sees the two parts in different ways, and we call these the \emph{colours} of the two parts. By the theorems of Kaplan and Simon and of Chernikov, the two colours cannot alternate in an indiscernible sequence if the theory is NTP$_2$.

Then we define a directed graph. Its vertices are copies of a \emph{block}, that is, of an infinite piece of the sequence. We fix some outer blocks, and an edge says that its two ends look like two consecutive blocks between these outer blocks. The definition does not mention $b$, and the graph has an infinite forward chain. We can move every closed walk of length $n$ such that its first edge goes from the first colour to the second one, up to an equivalence relation between colours. So the other $n-1$ edges have to lead back from the second colour to the first one. We choose the outer blocks such that this is impossible, by an induction on the number of steps that we allow for the way back (Proposition~\ref{prop:block}). The outer blocks and the formula depend on $n$.

The induction needs two lemmas: if two colours can alternate on arbitrarily many blocks, then they can do so from one index to the next, and the relation ``can alternate'' is transitive. Section~\ref{sec:mixing} proves them with forking.

Chernikov's proof of Theorem~\ref{thm:B} \cite{CSOP} has an idea in common with this one: NTP$_2$ bounds how often two kinds of blocks can alternate, and outer blocks with as many alternations as possible exclude a way back (compare Subsection~\ref{sub:idea}). But it starts from a formula with $\mathrm{SOP}_3$, it does not use forking, and it chooses infinitely many outer blocks, which work for all $n$ at the same time. They give a partial type as in Subsection~\ref{sub:results}, first for a tuple $x$.

\subsection{How to read this paper}\label{sub:organization}

Sections \ref{sec:distributions}, \ref{sec:extension} and~\ref{sec:properties} prove Theorem~\ref{thm:A}, and Sections~\ref{sec:finite} and~\ref{sec:mixing} prove Theorem~\ref{thm:B}. The two parts are independent of each other. Appendix~\ref{sec:resilience} proves that NTP$_2$ theories are resilient, which we use for Theorem~\ref{thm:B}, and it can be read on its own. In Section~\ref{sec:questions} we return to the example and state two open questions: is there an NTP$_2$ and NSOP theory in which one formula has an infinite forward chain and no closed walks at all, and is there a countably categorical example for Theorem~\ref{thm:A}?

\subsection{Definitions}\label{sub:definitions}

Let $T$ be a complete first-order theory with infinite models, and let $\M$ be a monster model of $T$, that is, a very saturated and strongly homogeneous model. All languages have one sort. Tuples of variables and of elements are finite unless we say otherwise. When we say that a formula has one of the following properties, it has no parameters. A family $(\varphi_i(x))_{i\in I}$ of formulas is \emph{$k$-inconsistent} if no $k$ of these formulas, with different indices, have a common solution. Let $\omega^{<\omega}$ be the set of all finite sequences of natural numbers, and let $\eta i$ be the sequence $\eta$ extended by $i$.

\begin{definition}\label{def:properties}
Let $\varphi(x;y)$ be a formula.
\begin{enumerate}[label=(\roman*)]
\item It has the \emph{tree property} if there are $k\ge2$ and tuples $a_\eta$ for $\eta\in\omega^{<\omega}$ such that $(\varphi(x;a_{\eta i}))_{i<\omega}$ is $k$-inconsistent for every $\eta\in\omega^{<\omega}$, and $\{\varphi(x;a_{\sigma|n}) : n<\omega\}$ is consistent for every $\sigma\in\omega^\omega$.
\item It has the \emph{tree property of the second kind}, or TP$_2$, if there are $k\ge2$ and tuples $a_{ij}$ for $i,j<\omega$ such that $(\varphi(x;a_{ij}))_{j<\omega}$ is $k$-inconsistent for all $i$, and $\{\varphi(x;a_{i\sigma(i)}) : i<\omega\}$ is consistent for all $\sigma\in\omega^\omega$.
\item It has the \emph{strict order property}, or SOP, if there are tuples $a_i$ for $i<\omega$ such that $\varphi(\M;a_i)\subsetneq\varphi(\M;a_j)$ for all $i<j$.
\item Suppose that $x$ and $y$ have the same length. For $n\ge3$ the formula has $\mathrm{SOP}_n$ if, as in Subsection~\ref{sub:question}, there are tuples $a_i$ for $i<\omega$ such that $\varphi(a_i;a_j)$ holds for all $i<j$, but there is no closed walk of length exactly $n$, where vertices may be repeated.
\end{enumerate}
The theory $T$ has one of these properties if some formula has it in $T$. It is \emph{simple} if it does not have the tree property, and it is NTP$_2$, NSOP or $\mathrm{NSOP}_n$ if it does not have TP$_2$, SOP or $\mathrm{SOP}_n$, respectively.
\end{definition}

In \cite[Definition 3.1]{Ch} only $k=2$ is allowed in the definition of TP$_2$. This gives the same class of NTP$_2$ theories, because a theory with TP$_2$ in our sense also has a formula for which we can take $k=2$ \cite[Proposition 5.7]{KKS}. If the entry of a paper in the bibliography names an arXiv version, then the numbers of statements, sections and pages refer to that version.

\section{What one can see of a distribution of linear orders}\label{sec:distributions}

In this section and the next two we prove Theorem~\ref{thm:A}. We shall construct a theory $T$ as follows. The elements of a model of $T$ carry a random linear order: every finite set of elements has a probability distribution on its linear orders, and these distributions fit together. The language sees only approximations to these distributions. In this section we explain why such a theory is not simple, and we define random orders and their approximations. The difficult part is Section~\ref{sec:extension}, where we show that there is a theory of this kind with quantifier elimination. In Section~\ref{sec:properties} we verify its properties.

\subsection{Three points}\label{sub:three}

We choose a linear order on three points $x,y,z$ at random, with any distribution. No linear order satisfies all three relations $x<y$, $y<z$ and $z<x$. So at most two of them hold, and hence
\begin{equation}\label{eq:three}
\Pr(x<y)+\Pr(y<z)+\Pr(z<x)\le2 .
\end{equation}

Suppose for a moment that a formula $E(x,y)$ could say that $x$ comes before $y$ with probability greater than $\frac23$. By \eqref{eq:three}, $E$ has no \emph{directed triangle}, that is, $E(x,y)$, $E(y,z)$ and $E(z,x)$ never hold at the same time. But $E$ can have an infinite forward chain. For example, if one linear order has probability $1$, then $E$ is this order.

These two facts alone give the tree property. Suppose that the rational numbers are among our points and that $E(p,q)$ holds for all rational numbers $p<q$, for example because their usual order has probability $1$. We build a tree of intervals. Inside each interval we choose infinitely many smaller intervals, one to the right of the other. So we have rational numbers $p_\eta<q_\eta$ for all finite sequences $\eta$ of natural numbers, such that
\[
p_\eta<p_{\eta i}<q_{\eta i}<p_{\eta j}<q_\eta\qquad\text{for all }i<j .
\]
With $\eta$ we associate the formula $E(p_\eta,x)\wedge E(x,q_\eta)$. Along a branch of the tree the intervals are nested, and so finitely many formulas on a branch have a common solution, namely any rational number inside the smallest interval. But if $x$ satisfies the formulas for $\eta i$ and $\eta j$ with $i<j$, then $E(x,q_{\eta i})$, $E(q_{\eta i},p_{\eta j})$ and $E(p_{\eta j},x)$ hold, and this is a directed triangle. So these two formulas are inconsistent.

\begin{remark}\label{rem:long}
A directed triangle is a closed walk of length $3$, and longer closed walks for $E$ are possible. Let $n\ge4$, and suppose that each of the $n$ rotations of a linear order $x_0<x_1<\dots<x_{n-1}$ has probability $\frac1n$. Then each of the relations $x_0<x_1$, $x_1<x_2$, \dots, $x_{n-1}<x_0$ fails for exactly one rotation, and so it has probability $1-\frac1n>\frac23$. On the other hand, in every linear order at most $n-1$ of the $n$ relations along a closed walk hold, and so their probabilities, counted with repetitions, add up to at most $n-1$. Hence there is no closed walk of length $n$ if we replace $\frac23$ by $1-\frac1n$.
\end{remark}

\subsection{Random orders}\label{sub:random}

For a finite set $U$ let $\Delta(U)$ be the set of all probability distributions on the finite set $\Lin(U)$ of all strict linear orders on $U$. If $U$ has at most one element, then $\Delta(U)$ has exactly one element. For $V\subseteq U$ and $\nu\in\Delta(U)$ let $\nu|_V\in\Delta(V)$ be the distribution of the order that we obtain on $V$ if we choose an order on $U$ according to $\nu$. A bijection from $U$ to $U'$ \emph{transports} every $\nu\in\Delta(U)$ to an element of $\Delta(U')$. We write $\Delta(m)$ for $\Delta(\{1,\dots,m\})$. For a tuple $\bar a=(a_1,\dots,a_m)$ of distinct elements of $U$ let $\nu_{\bar a}\in\Delta(m)$ be the distribution to which the bijection $a_i\mapsto i$ transports $\nu|_{\{a_1,\dots,a_m\}}$.

Let $d(\nu,\nu')$ be the total variation distance of $\nu,\nu'\in\Delta(U)$. This is the largest difference between the probabilities that $\nu$ and $\nu'$ give to the same subset of $\Lin(U)$, and it is equal to $\frac12\sum_{o\in\Lin(U)}\abs{\nu(o)-\nu'(o)}$. So $d(\nu|_V,\nu'|_V)\le d(\nu,\nu')$ for all $V\subseteq U$, and for $\nu,\nu',\rho\in\Delta(U)$ and $0\le t\le1$ we have
\begin{equation}\label{eq:convex}
d((1-t)\nu+t\nu',\rho)\le(1-t)\,d(\nu,\rho)+t\,d(\nu',\rho).
\end{equation}

\begin{lemma}\label{lem:marginal}
Let $V\subseteq U$ be finite sets, and let $\nu\in\Delta(U)$ and $\rho\in\Delta(V)$. Then there is a $\nu'\in\Delta(U)$ with $\nu'|_V=\rho$ and $d(\nu,\nu')\le d(\nu|_V,\rho)$.
\end{lemma}

\begin{proof}
For $o\in\Lin(V)$ let $\kappa_o\in\Delta(U)$ be the conditional distribution of $\nu$ given that the restriction to $V$ is $o$. If this event has probability $0$, let $\kappa_o$ be any distribution on orders that extend $o$. Then $\nu$ is the sum of all $\nu|_V(o)\,\kappa_o$. We change only the weights and let $\nu'$ be the sum of all $\rho(o)\,\kappa_o$. Then $\nu'|_V=\rho$, and $d(\nu,\nu')\le\frac12\sum_{o\in\Lin(V)}\abs{\nu|_V(o)-\rho(o)}=d(\nu|_V,\rho)$.
\end{proof}

\begin{definition}\label{def:random}
A \emph{random order} on a set $M$ is a family $\mu=(\mu_U)$ with $\mu_U\in\Delta(U)$ for all finite sets $U\subseteq M$ such that $\mu_V=\mu_U|_V$ whenever $V\subseteq U$.
\end{definition}

If $M$ is finite, then we identify $\mu$ with $\mu_M$. We write $\mu|_X$ for the restriction of $\mu$ to a subset $X$ of $M$, and $\mu_{\bar a}$ for $(\mu_U)_{\bar a}$, where $U$ is the set of the entries of $\bar a$. We write $\mu(a<b)$ for the probability that $a$ comes before $b$. Convex combinations of random orders on $M$ are random orders on $M$, and bijections transport random orders.

\begin{lemma}\label{lem:amalgam}
Let $\mu$ be a random order on a set $M$, let $U$ be a finite set, and let $\nu\in\Delta(U)$. If $\mu$ and $\nu$ have the same restriction to $M\cap U$, then there is a random order on $M\cup U$ that extends both.
\end{lemma}

\begin{proof}
Let $P=M\cap U$, and let $F$ be a finite subset of $M$ that contains $P$. We choose an order on $P$ according to $\mu|_P=\nu|_P$. Given this order, we choose independently an extension to $F$ and an extension to $U$, according to the conditional distributions of $\mu|_F$ and $\nu$. They have a common extension to $F\cup U$: if $x\in F\setminus P$ and $y\in U\setminus P$ lie above the same elements of $P$, then we let $x$ come before $y$. This gives a distribution on $F\cup U$ that extends $\mu|_F$ and $\nu$. The construction commutes with the restriction to a smaller set $F$ that contains $P$. So these distributions define a random order on $M\cup U$.
\end{proof}

Finally, let $w=(w_1,\dots,w_s)$ be a tuple in $M$, possibly with repetitions. An order on the set of its entries determines, for all $i$ and $j$, which of the relations $w_i<w_j$, $w_i=w_j$ and $w_j<w_i$ holds. We call this information the \emph{order type} of $w$. It also says which entries are equal, and we shall need this in the proof of Proposition~\ref{prop:ntp2}. For given $s$ there are only finitely many order types. A random order on $M$ defines a distribution on them.

\subsection{Labels}\label{sub:labels}

We now define what the language sees of a random order. For $k\ge1$ let $r_k=2^{-k-4}$. For $k\ge1$ and $m\ge2$ we fix a finite set $G_{m,k}\subseteq\Delta(m)$ such that every element of $\Delta(m)$ has distance at most $r_k$ from some element of $G_{m,k}$. This is possible because $\Delta(m)$ is compact. For every $g\in G_{m,k}$ the language has an $m$-ary relation symbol $R_{k,g}$. The formula $R_{k,g}(\bar a)$ says that the distribution of $\bar a$ is approximately $g$.

An \emph{observation} in a set $M$ is a pair $\alpha=(\bar a,k)$, where $\bar a$ is a tuple of length at least $2$ in $M$ without repetitions and $k\ge1$. We call $k$ the \emph{precision} of $\alpha$. The set of the entries of $\bar a$ is the \emph{support} of $\alpha$, and we say that $\alpha$ contains these elements. If there is exactly one $g\in G_{m,k}$ such that $R_{k,g}(\bar a)$ holds, where $m$ is the length of $\bar a$, then we call $g$ the \emph{label} of $\alpha$, and we denote it by $c_\alpha$ or $c_k(\bar a)$. If $\nu$ is a random order on a set that contains the support, then the \emph{error} of $\alpha$ with respect to $\nu$ is
\[
\err_\nu(\alpha)=d(\nu_{\bar a},c_\alpha).
\]
We say that $\alpha$ is \emph{accurate} with respect to $\nu$ if its error is at most $r_k$.

In our structures every observation will have a label, and for some random order $\mu$ all observations will be accurate, or their errors will be only slightly larger. The labels of all precisions together determine $\mu$, because the errors tend to $0$. But finitely many labels need not determine $\mu$. Conversely, $\mu$ does not determine the labels: if several elements of $G_{m,k}$ have a distance of at most $r_k$ from $\mu_{\bar a}$, then with each of them as the label the observation $(\bar a,k)$ is accurate. So for the same random order one choice of the labels can make a formula true, and another choice can make it false. Section~\ref{sec:properties} uses this freedom, and Lemma~\ref{lem:glue} says when all accurate labels are allowed.

We can now replace the relation $E$ of Subsection~\ref{sub:three} by formulas. For $k\ge1$ let $E_k(x,y)$ be the formula which says that $x\ne y$ and that the label $c_k(x,y)$ gives a probability greater than $1-\frac32r_k$ to the order $1<2$. The second part is a finite disjunction of formulas $R_{k,g}(x,y)$. The formulas $E_k$ do not define the relation $E$, but they have the two properties that we need.

\begin{lemma}\label{lem:edges}
Let $\mu$ be a random order on a set $M$ in which every observation has a label, and suppose that for all $k$ every observation of precision $k$ has an error of at most $\frac32r_k$.
\begin{enumerate}[label=(\roman*)]
\item\label{edge:real} If $E_k(a,b)$ holds, then $\mu(a<b)>1-3r_k$. So $E_k$ has no closed walk of length $n$ if $3nr_k\le1$, and $E_1$ has no directed triangle.
\item\label{edge:chain} If $\mu(a<b)=1$ and $((a,b),k)$ is accurate, then $E_k(a,b)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
The first sentence of \ref{edge:real} is clear. If there is a closed walk of length $n$, then the probabilities along this walk add up to more than $n(1-3r_k)\ge n-1$, and this is impossible by Remark~\ref{rem:long}. For $k=1$ and $n=3$ we have $3nr_k=\frac9{32}\le1$. In \ref{edge:chain} the label gives a probability of at least $1-r_k$ to the order $1<2$.
\end{proof}

\section{One more point with finite precision}\label{sec:extension}

In this section we construct the theory $T$. For quantifier elimination we need the following. If a new element with certain labels can be added to a given structure, then finitely many labels of the old elements must guarantee this. We first show why this is a problem, and how we solve it. Then we define a class $\K$ of structures and prove the main lemma of this section, Lemma~\ref{lem:onepoint}, which adds one new point. The axioms of $T$ say that every such point exists, as far as finitely many labels and functions describe it.

\subsection{Why labels are not enough}\label{sub:difficulty}

We look at three points again. Suppose that $u$ and $w$ are given, and that we want to add an element $v$ with $\Pr({u<v})\ge p$ and $\Pr(v<w)\ge p'$, where $p,p'<1$ and $p+p'>1$. By \eqref{eq:three} this is impossible if $\Pr(u<w)<p+p'-1$. In the critical case $\Pr(u<w)=p+p'-1$ there is exactly one way to do it, because every order that occurs must satisfy exactly two of the relations $u<v$, $v<w$ and $w<u$.

\medskip
\begin{center}
\begin{tabular}{lccc}
order & $u<v<w$ & $v<w<u$ & $w<u<v$\\
\hline
probability & $\vphantom{\Big|}p+p'-1$ & $1-p$ & $1-p'$
\end{tabular}
\end{center}
\medskip

Labels lead to such conditions. For the moment we use only labels, and we require that all observations are accurate. Let $g\in G_{2,k}$ be a label that gives the largest probability to the order $1<2$, and let $p+r_k$ be this probability. It is at least $1-r_k$. So the label $g$ is accurate for $(u,v)$ if and only if $\Pr(u<v)\ge p$, and an element $v$ with $c_k(u,v)=c_k(v,w)=g$ can be added only if $\Pr(u<w)\ge2p-1$. But no finite list of observations of $u$ and $w$ always tells us whether this is true. Indeed, let $\Pr(u<w)$ tend to $2p-1$ from below. Then some choice of the labels on the list occurs infinitely often, and it is also accurate for the limit $2p-1$, where $v$ can be added. So no quantifier-free formula about $u$ and $w$ says whether such an element $v$ can be added. We solve this problem in two steps.

\emph{Arrows.} In the critical case the errors are as large as they may be. So we allow a slightly larger error for certain tuples, and we mark these tuples in the language. We use unary functions $f_n$ for $n\ge1$, and we say that there is an \emph{arrow} from $v$ to $u$ if $u=f_n(v)\ne v$ for some $n$. A tuple is marked if there are arrows from one of its entries to all others. The additional error is small if the numbers $n$ are large. Now let three points $u,v,w$ be given, without arrows from $u$ or $w$ to $v$, for which all observations are accurate, and consider finitely many conditions on the labels and arrows of $v$. We add arrows from $v$ to $u$ and to $w$, with functions $f_n$ that do not occur in these conditions. Then the conditions remain true, and now there is some room: they can still be satisfied if the distribution on $u$ and $w$ changes a little. So it is enough to know finitely many labels of $u$ and $w$.

\emph{Margins.} But the conditions may also say that there are arrows from $v$ to $u$ and to $w$. Then the same problem occurs with slightly smaller numbers $p$ and $p'$. So we require that marked tuples always leave some room. It is not enough to require this for every tuple separately. In the example, each of the two conditions on $v$ alone leaves a lot of room, because we can put $v$ at the end or at the beginning, but both conditions together leave no room. Larger numbers of conditions can be critical together in a similar way. So we have to consider finite sets of tuples that are marked from one element.

The same difficulty occurs in Chernikov's construction of a simple theory without elimination of hyperimaginaries \cite{Ch3}, where the elements have positions on a circle that the language sees only approximately. There, too, unary functions mark where a bound for the errors is relaxed, but the bounds are of another kind: they concern sums of errors along walks. In Chernikov's proof of Theorem~\ref{thm:A} \cite{CSOP} the errors concern random orders, as here. Also there a larger error is allowed for a tuple if unary functions lead from one of its entries to all others, and finite sets have to leave a margin that depends on their size.

\subsection{The class of structures}\label{sub:class}

The language $L$ consists of the relation symbols $R_{k,g}$ of Subsection~\ref{sub:labels} and of a unary function symbol $f_n$ for every $n\ge1$. It is countable and has no constant symbols. We allow the empty structure. As above, there are arrows from $x$ to all $f_n(x)\ne x$.

We first define two notions. The \emph{tolerance} of an observation is the error that we allow for it. A \emph{margin} guarantees that finitely many observations can have smaller errors than allowed at the same time. Let $M$ be an $L$-structure in which every observation has a label and in which there is no directed cycle of arrows.

\emph{Tolerances.} A \emph{source} of an observation $\alpha=(\bar a,k)$ is an element $v$ of its support such that there are arrows from $v$ to all other elements of the support. There is at most one source, because there is no directed cycle. The \emph{tolerance} of $\alpha$ is $q_\alpha=r_k+\varepsilon_\alpha$, where $\varepsilon_\alpha$ is defined as follows. If $\alpha$ has the source $v$, then $\varepsilon_\alpha=2^{-n}r_k$ for the least number $n$ such that all other elements of the support are among $f_1(v),\dots,f_n(v)$. If $\alpha$ has no source, then $\varepsilon_\alpha=0$. So $r_k\le q_\alpha\le\frac32r_k$.

\emph{Margins.} Let $S$ be a nonempty finite set of observations in $M$ with a common source $v$. Let $Y_S$ be the set of all elements other than $v$ in the supports of these observations. We put
\begin{equation}\label{eq:beta}
\eta_S=\min_{\alpha\in S}\varepsilon_\alpha,\qquad \beta_S=\Bigl(\frac{\eta_S}8\Bigr)^{\abs S},\qquad h_S=\min\{h\ge1 : 3r_h\le\beta_S\}.
\end{equation}
We say that $S$ has a \emph{margin} if there is a $\nu\in\Delta(Y_S\cup\{v\})$ such that
\begin{enumerate}[label=(M\arabic*)]
\item\label{M1} $\err_\nu(\alpha)\le q_\alpha-2\beta_S$ for all $\alpha\in S$, and
\item\label{M2} $\err_\nu(\alpha)\le\frac32r_{h_S}$ for all observations $\alpha$ in $Y_S$ of precision $h_S$.
\end{enumerate}

So there is a distribution for which all errors in $S$ are smaller than allowed, by at least $2\beta_S$. At most one half of this room is used up when we correct the distribution on $Y_S$ in Lemma~\ref{lem:margin}, and so at least the other half remains. This distribution need not be a restriction of the random order in condition \ref{K3} below, but on $Y_S$ it is close to that random order, because it fits the labels of precision $h_S$. If the source and the tolerances of the observations in $S$ are given, then it depends only on finitely many labels whether $S$ has a margin. So we can copy margins from one structure to another.

\begin{definition}\label{def:class}
The class $\K$ consists of all $L$-structures $M$ such that
\begin{enumerate}[label=(K\arabic*)]
\item\label{K1} every observation in $M$ has a label, and no relation $R_{k,g}$ holds for a tuple with a repeated entry,
\item\label{K2} there is no directed cycle of arrows,
\item\label{K3} there is a random order $\mu$ on $M$ such that $\err_\mu(\alpha)\le q_\alpha$ for every observation $\alpha$ in $M$, and
\item\label{K4} every nonempty finite set of observations in $M$ with a common source has a margin.
\end{enumerate}
\end{definition}

So by \ref{K3} every observation without a source is accurate with respect to $\mu$. If we define a structure by its functions and by the labels of its observations, then we always mean that \ref{K1} holds.

\begin{example}\label{ex:order}
Every linear order $(M,<)$ gives a structure in $\K$. We take the random order on $M$ for which the restriction of $<$ to every finite subset has probability $1$. We let all functions $f_n$ be the identity, and we choose the labels such that all observations are accurate. There are no arrows, and so \ref{K2} and \ref{K4} hold trivially.
\end{example}

\begin{lemma}\label{lem:basic}
Let $M\in\K$.
\begin{enumerate}[label=(\roman*)]
\item\label{basic:unique} There is only one random order $\mu$ on $M$ as in \textup{\ref{K3}}. We denote it by $\mu^M$. So isomorphisms in $\K$ transport the random orders.
\item\label{basic:subset} For $X\subseteq M$ let $M[X]$ be the structure with universe $X$ and with the same labels as in $M$, in which $f_n(x)$ has the same value as in $M$ if this value belongs to $X$, and $f_n(x)=x$ otherwise. Then $M[X]\in\K$, and $\mu^{M[X]}=\mu^M|_X$. So $\K$ is closed under substructures.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\mu$ and $\mu'$ are two random orders as in \ref{K3}, then $d(\mu_{\bar a},\mu'_{\bar a})\le3r_k$ for all observations $(\bar a,k)$ in $M$. Since $r_k$ tends to $0$, we have $\mu=\mu'$. For \ref{basic:subset} we note that an observation in $X$ has the same label, the same source and the same tolerance in $M[X]$ as in $M$.
\end{proof}

In general $M[X]$ is not a substructure of $M$, because it forgets the values of the functions that lie outside of $X$. The inclusion of $M[X]$ into $M$ is an embedding if and only if $X$ is closed under all functions.

\begin{lemma}\label{lem:universal}
There is a set $T_0$ of universal $L$-sentences such that $\K$ is the class of all models of $T_0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:basic}\ref{basic:subset} it suffices to show that $\K$ is closed under ultraproducts. Let $M$ be an ultraproduct of structures $M_i\in\K$. Then \ref{K1} and \ref{K2} hold in $M$, because they are first-order. Every finite set $F\subseteq M$ is given by finite sets $F_i\subseteq M_i$, and we let $\mu_F$ be the limit of the distributions $\mu^{M_i}|_{F_i}$ along the ultrafilter. This defines a random order $\mu$ on $M$.

Let $\alpha$ be an observation in $M$ of precision $k$, given by observations $\alpha_i$ in $M_i$. For almost all $i$ they have the same label as $\alpha$. So $\err_\mu(\alpha)$ is at most the limit of the tolerances $q_{\alpha_i}$. This limit is $q_\alpha$: if $\alpha$ has a source, then $\varepsilon_{\alpha_i}=\varepsilon_\alpha$ for almost all $i$, and if $\alpha$ has no source, then for every $n$ we have $\varepsilon_{\alpha_i}<2^{-n}r_k$ for almost all $i$. This proves \ref{K3}. For \ref{K4} we note that it depends only on finitely many labels and finitely many numbers $\varepsilon_\alpha$ whether a finite set $S$ has a margin, and for almost all $i$ they are the same for the corresponding set in $M_i$.
\end{proof}

\subsection{How to use margins}\label{sub:margins}

A set with a margin leaves some room over every distribution on $Y_S$ that fits the labels.

\begin{lemma}\label{lem:margin}
Let $M$ be an $L$-structure that satisfies \textup{\ref{K1}} and \textup{\ref{K2}}, and let $S$ be a set of observations in $M$ with a common source $v$ that has a margin. Let $\rho\in\Delta(Y_S)$ be such that $\err_\rho(\alpha)\le\frac32r_{h_S}$ for all observations $\alpha$ in $Y_S$ of precision $h_S$. Then there is a $\nu\in\Delta(Y_S\cup\{v\})$ with $\nu|_{Y_S}=\rho$ and $\err_\nu(\alpha)\le q_\alpha-\beta_S$ for all $\alpha\in S$.
\end{lemma}

\begin{proof}
Let $\nu_0$ be a distribution as in \ref{M1} and \ref{M2}. We claim that $d(\nu_0|_{Y_S},\rho)\le\beta_S$. This is clear if $Y_S$ has only one element. Otherwise let $\bar y$ be an enumeration of $Y_S$. The observation $(\bar y,h_S)$ has an error of at most $\frac32r_{h_S}$ with respect to both distributions, and so their distance is at most $3r_{h_S}\le\beta_S$. By Lemma~\ref{lem:marginal}, there is a $\nu$ with $\nu|_{Y_S}=\rho$ and $d(\nu_0,\nu)\le\beta_S$. So every error increases by at most $\beta_S$.
\end{proof}

The next lemma tells us when a structure with one more point belongs to $\K$. In particular, it says that accurate observations never cause a problem. We shall use it twice in this section and once more in Section~\ref{sec:questions}.

\begin{lemma}\label{lem:member}
Let $P$ be an $L$-structure that satisfies \textup{\ref{K1}}, and let $v\in P$ be an element such that $P\setminus\{v\}$ is a substructure that belongs to $\K$. Let $\mu$ be a random order on $P$ that extends the random order of $P\setminus\{v\}$, and let $S_0$ be a set of observations with the source $v$. Suppose that
\begin{enumerate}[label=(\alph*)]
\item\label{mem:margin} every nonempty finite subset of $S_0$ has a margin, and $\err_\mu(\alpha)\le q_\alpha$ for all $\alpha\in S_0$;
\item\label{mem:small} $\err_\mu(\alpha)\le r_k+\frac12\varepsilon_\alpha$ for all other observations $\alpha=(\bar a,k)$ that contain $v$; for example, this is true if they are accurate with respect to $\mu$.
\end{enumerate}
Then $P$ belongs to $\K$.
\end{lemma}

\begin{proof}
No arrow leads to $v$, and so \ref{K2} holds. Condition \ref{K3} holds with $\mu$. For \ref{K4}, let $S$ be a nonempty finite set of observations with a common source. If the source is not $v$, then $S$ has a margin because $P\setminus\{v\}\in\K$. Now let the source be $v$, and let $S_1=S\cap S_0$. If $S_1=S$, then $S$ has a margin by \ref{mem:margin}. For all $\alpha\in S\setminus S_1$ we have $\err_\mu(\alpha)\le q_\alpha-\frac12\varepsilon_\alpha\le q_\alpha-\frac12\eta_S$ by \ref{mem:small}, and $2\beta_S\le\frac14\eta_S$. If $S_1$ is empty, then the restriction of $\mu$ shows that $S$ has a margin. From now on let $S_1$ be nonempty and different from $S$.

This is the only difficult case. The idea is to mix two distributions that agree on the old points. With respect to $\mu$, the observations in $S\setminus S_1$ have some room. We add a small part of a distribution for which the observations in $S_1$ have some room. We write $Y=Y_S$, $\eta=\eta_S$ and $\beta=\beta_S$. First we find a $\nu'\in\Delta(Y\cup\{v\})$ such that $\nu'|_Y=\mu|_Y$, and $\err_{\nu'}(\alpha)\le q_\alpha-\beta_{S_1}$ for all $\alpha\in S_1$. Let $Y_1=Y_{S_1}$. By Lemma~\ref{lem:margin} for $S_1$ and $\mu|_{Y_1}$, there is a distribution on $Y_1\cup\{v\}$ that agrees with $\mu$ on $Y_1$ and for which the errors in $S_1$ are as required. By Lemma~\ref{lem:amalgam}, it has a common extension $\nu'$ with $\mu|_Y$.

Now let $\nu$ be the convex combination of $\mu|_{Y\cup\{v\}}$ and $\nu'$ with the weights $1-\frac\eta4$ and $\frac\eta4$. Then $\nu|_Y=\mu|_Y$, and so \ref{M2} holds. We use \eqref{eq:convex} to check \ref{M1}. If $\alpha\in S\setminus S_1$, then $\err_\nu(\alpha)\le\err_\mu(\alpha)+\frac14\eta\le q_\alpha-\frac14\eta\le q_\alpha-2\beta$, because no distance is greater than $1$. If $\alpha\in S_1$, then $\err_\nu(\alpha)\le q_\alpha-\frac\eta4\beta_{S_1}$. Since $\eta_{S_1}\ge\eta$ and $\abs{S_1}\le\abs S-1$, we have
\[
\frac\eta4\,\beta_{S_1}\ge\frac\eta4\Bigl(\frac\eta8\Bigr)^{\abs S-1}=2\beta .
\]
So \ref{M1} holds, and $S$ has a margin. (This is the reason for the exponent $\abs S$ in the definition of $\beta_S$.)
\end{proof}

\subsection{One new point}\label{sub:points}

Now we have an element $v$ of a structure $N$, and we want to add a copy of $v$ to another structure $M$ that contains the same old elements. The next lemma says that this is possible if the labels of the old elements are the same up to a certain precision $l'$. Their functions may differ. The set $J$ stands for the functions $f_n$ in a given formula.

\begin{lemma}\label{lem:onepoint}
Let $N\in\K$, let $X_0\subseteq N$ be a finite set, and let $v\in N\setminus X_0$ be an element such that no arrow of $N$ leads from an element of $X_0$ to $v$. Let $J$ be a finite set of positive integers, and let $l\ge1$. Then there is an $l'\ge l$ with the following property.

Let $M\in\K$ be a structure with $X_0\subseteq M$ and $v\notin M$ such that all observations in $X_0$ of precision at most $l'$ have the same label in $M$ as in $N$. Then there is an extension $M'\in\K$ of $M$ with universe $M\cup\{v\}$ such that
\begin{enumerate}[label=(\roman*)]
\item\label{one:labels} all observations in $X_0\cup\{v\}$ of precision at most $l$ have the same label in $M'$ as in $N$;
\item\label{one:arrows} for every $n\in J$, if $f_n(v)\in X_0$ in $N$, then $f_n(v)$ is the same element in $M'$, and otherwise $f_n(v)=v$ in $M'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. We make room.} Let $P$ be the structure $N[X_0\cup\{v\}]$ with additional arrows from $v$ to all elements $u\in X_0$ to which no arrow of $N$ leads from $v$. We put $f_n(v)=u$, with different numbers $n$ for different elements $u$. We choose these numbers outside $J$ and larger than some $n_0$ such that all elements of $X_0$ to which arrows of $N$ lead from $v$ are among $f_1(v),\dots,f_{n_0}(v)$. The new values may replace old values of $f_n(v)$ with $n>n_0$. In $P$ every observation that contains $v$ has the source $v$, and $N[X_0]$ is a substructure.

We show that $P\in\K$. We apply Lemma~\ref{lem:member} to the restriction of $\mu^N$ and to the set $S_0$ of all observations in $X_0\cup\{v\}$ that have the source $v$ in $N$. They have the same tolerance in $P$ as in $N$: if $u\in X_0$ and $n\le n_0$, then $f_n(v)=u$ holds in $P$ if and only if it holds in $N$. So \ref{mem:margin} holds by Lemma~\ref{lem:basic}\ref{basic:subset}. The other observations that contain $v$ have no source in $N$, because no arrow of $N$ leads from $X_0$ to $v$. So they are accurate, and \ref{mem:small} holds.

\emph{Step 2. The precision $l'$.} Let $S^*$ be the finite set of all observations in $P$ that contain $v$ and have a precision of at most $l$. In Step~4 we shall need that every nonempty subset $S$ of $S^*$ has a margin in the new structure. This does not follow from a margin of $S^*$, because a smaller set has to leave more room: we have $\eta_S\ge\eta_{S^*}$ and $\abs S\le\abs{S^*}$, and so $\beta_S\ge\beta_{S^*}$. Therefore we shall copy the margin of every set $S$ separately, and we choose one precision that is large enough for all of them. If $X_0$ is empty, then $S^*$ is empty, and we put $l'=l$. Otherwise we put $l'=\max(l,h_{S^*})$. Since $\beta_S\ge\beta_{S^*}$, we have
\begin{equation}\label{eq:precision}
h_S\le h_{S^*}\le l'\qquad\text{for all nonempty }S\subseteq S^* .
\end{equation}

\emph{Step 3. The random order.} Let $M$ be given, and let $\mu=\mu^M$. We look for a random order $\mu'$ on $M\cup\{v\}$ that extends $\mu$ and satisfies $\err_{\mu'}(\alpha)\le q_\alpha$ for all $\alpha\in S^*$, where the labels and the tolerances are those in $P$. If $X_0$ is empty, then any extension will do. Otherwise let $h=h_{S^*}$. Since $h\le l'$, the observations in $X_0$ of precision $h$ have the same label in $M$ as in $P$. So their errors with respect to $\mu$ are at most $\frac32r_h$. Since $P\in\K$, the set $S^*$ has a margin in $P$, and $Y_{S^*}=X_0$. By Lemma~\ref{lem:margin} for $\rho=\mu|_{X_0}$, there is a $\nu\in\Delta(X_0\cup\{v\})$ that agrees with $\mu$ on $X_0$ and satisfies $\err_\nu(\alpha)\le q_\alpha$ for all $\alpha\in S^*$. By Lemma~\ref{lem:amalgam}, $\mu$ and $\nu$ have a common extension $\mu'$.

\emph{Step 4. The structure.} Let $M'$ have $M$ as a substructure, and let $f_n(v)$ be the same element in $M'$ as in $P$ for all $n$. The observations in $S^*$ get the same label as in $P$. For all other observations that contain $v$ we choose labels for which they are accurate with respect to $\mu'$. This gives \ref{one:labels}, and it gives \ref{one:arrows}, because the numbers of the new arrows in $P$ do not belong to $J$.

We show that $M'\in\K$. We apply Lemma~\ref{lem:member} to $\mu'$ and to the set $S^*$. Its elements have the source $v$ and the same tolerance in $M'$ as in $P$, and by Step~3 their errors are not larger than the tolerances. Every nonempty subset $S$ of $S^*$ has a margin in $P$. By \eqref{eq:precision}, the observations in $X_0$ of precision $h_S$ have the same label in $M'$ as in $P$. So $S$ also has a margin in $M'$. This gives \ref{mem:margin}, and \ref{mem:small} holds by the choice of the other labels.
\end{proof}

\subsection{The theory}\label{sub:theory}

For a tuple $a$ in an $L$-structure let $\gen a$ be the substructure generated by $a$. Its elements are the values of $L$-terms at $a$.

\begin{proposition}\label{prop:theory}
There is a complete $L$-theory $T$ with quantifier elimination and with infinite models such that all models of $T$ belong to $\K$, and every structure in $\K$ is a substructure of a model of $T$.
\end{proposition}

\begin{proof}
\emph{The axioms.} Let $g$ be an injective map from a subset of a structure in $\K$ to a structure in $\K$. We say that $g$ \emph{preserves the labels up to precision $l$} if $c_k(g(\bar a))=c_k(\bar a)$ for all observations $(\bar a,k)$ in the domain of $g$ with $k\le l$. Now let $N,X_0,v,J,l$ be as in Lemma~\ref{lem:onepoint}, and let $l'$ be the number that this lemma gives. We consider the following statement about a structure $M$. Every injective map $g\colon X_0\to M$ that preserves the labels up to precision $l'$ has an injective extension $g'\colon X_0\cup\{v\}\to M$ such that
\begin{enumerate}[label=(\alph*)]
\item\label{ax:labels} $g'$ preserves the labels up to precision $l$;
\item\label{ax:arrows} for every $n\in J$, if $f_n(v)\in X_0$, then $f_n(g'(v))=g(f_n(v))$, and otherwise $f_n(g'(v))=g'(v)$.
\end{enumerate}
Since $X_0$ and $J$ are finite and only finitely many labels occur, this can be expressed by an $L$-sentence. Let $T$ consist of $T_0$ and of all these sentences.

\emph{Models.} Let $M\in\K$. Let one of these sentences and a map $g$ into $M$ be given. We identify $X_0$ with its image under $g$, and we choose the new point $v$ outside $M$. Then Lemma~\ref{lem:onepoint} gives an extension of $M$ in $\K$ in which $g$ has a suitable extension $g'$. The map $g'$ remains suitable in all further extensions. Since $\K$ is closed under unions of chains, we can treat all sentences and all maps into $M$ one after the other, and we can repeat this countably many times. The union is a model of $T$ that contains $M$ as a substructure.

\emph{Quantifier elimination.} We use the usual criterion. Let $M$ and $N$ be models of $T$, let $a$ and $a'$ be tuples in $M$ and $N$ that have the same quantifier-free type, and let $\varphi(x,y)$ be a quantifier-free formula such that $M\models\varphi(b,a)$ for some $b$. We have to show that $N\models\exists x\,\varphi(x,a')$, and for this we may assume that $N$ is $\aleph_0$-saturated. Let $X\subseteq M$ be the finite set of the values at $(b,a)$ of all terms that occur in $\varphi$, including subterms and variables. Let $J$ be the set of all $n$ such that $f_n$ occurs in $\varphi$. The \emph{old} points are the elements of $X_0=X\cap\gen a$, and the others are \emph{new}. By \ref{K2} we can enumerate the new points as $v_1,\dots,v_s$ in such a way that $j<i$ whenever there is an arrow from $v_i$ to $v_j$. Let $X_i=X_0\cup\{v_1,\dots,v_i\}$. Then no arrow leads from $X_{i-1}$ to $v_i$; for the old points this holds because $\gen a$ is closed under the functions.

We copy the points one after the other. Let $g_0\colon X_0\to N$ be the map with $g_0(t(a))=t(a')$ for all terms $t$ with $t(a)\in X_0$. It is injective and preserves all labels. Let $i\ge1$, and suppose that we have extended it to an injective map $g_{i-1}\colon X_{i-1}\to N$ that preserves all labels. For every $l\ge1$, the axiom for $M,X_{i-1},v_i,J,l$ gives an extension of $g_{i-1}$ to $X_i$ with \ref{ax:labels} and \ref{ax:arrows}. Since $N$ is $\aleph_0$-saturated, one extension $g_i$ has these properties for all $l$ at the same time. So $g_i$ preserves all labels. For the functions we only have \ref{ax:arrows}.

Let $g=g_s$. We claim that $N\models\varphi(g(b),a')$. Since $g$ is injective and preserves all labels, it suffices to show that $g$ maps the value at $(b,a)$ of each term in $\varphi$ to the value of this term at $(g(b),a')$. By induction on the terms, this follows if $f_n(g(x))=g(f_n(x))$ for all $n\in J$ and all $x\in X$ with $f_n(x)\in X$. If $x\in X_0$, then $f_n(x)\in X_0$, and we use the definition of $g_0$. If $x=v_i$, then $f_n(x)$ is $v_i$ or an element of $X_{i-1}$, and we use \ref{ax:arrows}.

\emph{Completeness.} Since $L$ has no constant symbols and no relation symbols without arguments, quantifier elimination implies that every sentence has the same truth value in all models of $T$. By Example~\ref{ex:order}, $T$ has an infinite model. Hence $T$ is complete, and all its models are infinite.
\end{proof}

From now on we fix $T$, a monster model $\M$ of $T$, and its random order $\mu$.

\subsection{Two tools for the next section}\label{sub:tools}

Since all functions are unary, every term contains exactly one variable. So $\gen{a,b}=\gen a\cup\gen b$ for all tuples $a$ and $b$ in $\M$, and every union of substructures of $\M$ is a substructure. If $a$ and $a'$ are tuples in $\M$ with the same type, then there is an isomorphism from $\gen a$ to $\gen{a'}$ that maps $t(a)$ to $t(a')$ for all terms $t$. We call it the \emph{canonical map}. By Lemma~\ref{lem:basic}, it carries the random order on~$\gen a$ to the random order on~$\gen{a'}$.

The first tool allows us to glue structures, with a given random order on their union, and with any accurate labels for the new observations.

\begin{lemma}\label{lem:glue}
Let a small set $W$ be the union of sets $W_i$ for $i\in I$, and let every $W_i$ carry the structure of a member of $\K$. Suppose that for all $i,j\in I$ the set $W_i\cap W_j$ is closed under the functions of $W_i$ and of $W_j$ and inherits the same structure from both. Let $\nu$ be a random order on $W$ that extends the random orders of all structures $W_i$. For every observation in $W$ that is not an observation in one of the sets $W_i$ we choose a label for which it is accurate with respect to $\nu$. Then there is an injective map $\iota\colon W\to\M$ that preserves these labels and is an embedding on every $W_i$. If $W_i$ is a substructure of $\M$, then every tuple in $W_i$ has the same type in $\M$ as its image under $\iota$.
\end{lemma}

\begin{proof}
For $x\in W_i$ let $f_n(x)$ be as in $W_i$, and let the observations in $W_i$ keep their labels. By assumption this is well defined. Together with the chosen labels we obtain a structure on $W$ in which every $W_i$ is a substructure. We show that $W$ belongs to $\K$. The main point is that every arrow that starts in $W_i$ ends in $W_i$. So every directed cycle of arrows is contained in one of the sets $W_i$, and \ref{K2} holds. Every observation with a source in $W_i$ is an observation in $W_i$. So the observations that are not contained in one of the sets $W_i$ have no source. Since they are accurate, \ref{K3} holds with $\nu$. A nonempty finite set of observations with a common source is contained in one of the sets $W_i$, and so it has a margin. So \ref{K4} holds, and \ref{K1} is clear.

By Proposition~\ref{prop:theory} and the Löwenheim--Skolem theorem, $W$ is a substructure of a small model of $T$, and this model has an elementary embedding into $\M$. Let $\iota$ be its restriction to $W$. Quantifier elimination gives the last statement.
\end{proof}

The second tool is about indiscernible sequences.

\begin{lemma}\label{lem:common}
Let $(a_i)_{i\in I}$ be an infinite indiscernible sequence of tuples in $\M$, and let $t$ and $u$ be terms such that $t(a_i)=u(a_j)$ for some $i\ne j$. Then there is an element $d$ such that $t(a_l)=u(a_l)=d$ for all $l\in I$.
\end{lemma}

\begin{proof}
We may assume that $i<j$; otherwise we exchange $t$ and $u$. By indiscernibility, $t(a_i)=u(a_j)$ for all $i<j$. Let $i_1<i_2<i_3$ be elements of $I$. Then $t(a_{i_1})=u(a_{i_3})=t(a_{i_2})$ and $t(a_{i_1})=u(a_{i_2})$. By indiscernibility, the first equation shows that $t(a_l)$ is the same element $d$ for all $l\in I$. Then the second one shows that $u(a_{i_2})=d=t(a_{i_2})$, so $u(a_l)=t(a_l)=d$ for all $l$.
\end{proof}

Let $D$ be the intersection of all $\gen{a_i}$. By the lemma, $\gen{a_i}\cap\gen{a_j}=D$ for all $i\ne j$, and the canonical map from $\gen{a_i}$ to $\gen{a_j}$ fixes every element of $D$.

\section{The three properties}\label{sec:properties}

In this section we show that $T$ is not simple, that it is NSOP, and that it is NTP$_2$. Each proof uses another feature of the construction.

\begin{itemize}
\item \emph{Not simple.} There is an infinite chain for $E_1$, but no directed triangle.
\item \emph{NSOP.} Two random orders are joined by a segment. If a formula can be true at one end and false at the other end, then at some point some accurate labels make it true and others make it false.
\item \emph{NTP$_2$.} There are only polynomially many ways to insert a tuple into a linear order. So in an array with mutually indiscernible rows its distribution reacts noticeably to the column only in few rows.
\end{itemize}

The three proofs are independent of each other. The last two end in the same way: we have found a suitable random order, we choose labels, and Lemma~\ref{lem:glue} gives us elements of $\M$ that contradict our assumption.

\subsection{$T$ is not simple}\label{sub:tree}

\begin{proposition}\label{prop:tree}
The formula $E_1(y_1,x)\wedge E_1(x,y_2)$ has the tree property in $T$, and so $T$ is not simple. Moreover, $T$ has $\mathrm{SOP}_n$ for every $n\ge3$.
\end{proposition}

\begin{proof}
Example~\ref{ex:order} gives a structure on $\Q$ for the usual order, and we embed it into $\M$. Let $a_q$ be the image of $q\in\Q$. By Lemma~\ref{lem:edges}, for every $k$ the formula $E_k(a_p,a_q)$ holds for all $p<q$, and $E_k$ has no closed walk of length $n$ in $\M$ if $3nr_k\le1$. For $k=1$ and $n=3$ this gives the tree property, by the intervals in Subsection~\ref{sub:three}. For every $n\ge3$ some $k$ gives $\mathrm{SOP}_n$.
\end{proof}

\subsection{$T$ is NSOP}\label{sub:nsop}

\begin{proposition}\label{prop:nsop}
The theory $T$ is NSOP.
\end{proposition}

The idea is as follows. The strict order property gives a definable strict partial order $\theta$ on tuples with an indiscernible infinite chain. We take three members $a,b,c$ of the chain, in this order, and we move their joint distribution on a segment to another one, for which $b,c,a$ look like members of the chain in this order. All the time the pairs $(a,b)$ and $(a,c)$ have the same distribution. We keep the structures generated by $a$ and by $(b,c)$, so that $\theta(b,c)$ remains true, and we choose accurate labels for all other observations. For each truth value the points of the segment for which some choice gives $\theta(a,b)$ this value form a closed set. These two sets cover the segment, and so they meet. At a common point we choose accurate labels that make $\theta(a,b)$ true, and other accurate labels that make $\theta(a,c)$ false. (These are in general not the labels at the two ends.) This contradicts transitivity.

\begin{proof}
Suppose that $\varphi(x;y)$ has the strict order property. Let $\theta(y,y')$ be the formula which says that $\varphi(\M;y)\subsetneq\varphi(\M;y')$. It defines a strict partial order with an infinite chain. By quantifier elimination we may assume that $\theta$ is quantifier-free. By Ramsey's theorem and compactness, there is an indiscernible sequence $(a_i)_{i<\omega}$ such that $\theta(a_i,a_j)$ holds for all $i<j$. Let $A=\gen{a_0}$, $B=\gen{a_1}$ and $C=\gen{a_2}$, and let $D$ be the intersection of all $\gen{a_i}$. By Lemma~\ref{lem:common}, any two of the sets $A,B,C$ meet exactly in $D$.

\emph{Step 1. A segment of random orders.} Let $\rho_1$ be the restriction of $\mu$ to $A\cup B\cup C$. The canonical maps from $B$ to $A$, from $C$ to $B$ and from $A$ to $C$ fix all elements of $D$. So together they give a permutation $\pi$ of $A\cup B\cup C$ that maps $a_1,a_2,a_0$ to $a_0,a_1,a_2$. Let $\rho_0$ be the random order that $\pi$ transports to $\rho_1$, that is, $\pi_*\rho_0=\rho_1$. So with respect to $\rho_0$ the tuples $a_1,a_2,a_0$, in this order, look like the increasing sequence $a_0,a_1,a_2$ with respect to $\mu$. For $0\le t\le1$ let $\rho_t=t\rho_1+(1-t)\rho_0$. We claim that for all $t$
\begin{enumerate}[label=(\alph*)]
\item\label{seg:pieces} $\rho_t$ and $\mu$ have the same restrictions to $A$ and to $B\cup C$;
\item\label{seg:sym} the bijection $\tau\colon A\cup B\to A\cup C$ that is the identity on $A$ and the canonical map from $B$ to $C$ transports the restriction of $\rho_t$ to $A\cup B$ to its restriction to $A\cup C$.
\end{enumerate}
It suffices to check this for $t=1$ and $t=0$, and we use that canonical maps transport the restrictions of $\mu$. For $t=1$ we note that $\tau$ is the canonical map from $\gen{a_0,a_1}$ to $\gen{a_0,a_2}$. For $t=0$ we apply $\pi$. It is the canonical map from $\gen{a_0}$ to $\gen{a_2}$ on $A$, and the canonical map from $\gen{a_1,a_2}$ to $\gen{a_0,a_1}$ on $B\cup C$. This gives \ref{seg:pieces}. It maps the pairs $(a_0,a_1)$ and $(a_0,a_2)$ to $(a_2,a_0)$ and $(a_2,a_1)$. These two images have the same type by indiscernibility, and their canonical map is $\pi\tau\pi^{-1}$. This gives \ref{seg:sym}.

\emph{Step 2. Both truth values are possible.} We call an observation in $A\cup B$ \emph{mixed} if it is contained neither in $A$ nor in $B$. We keep the structures on $A$ and $B$, and for the mixed observations we choose any labels for which they are accurate with respect to $\rho_t$. We call such labels \emph{admissible} for $t$. The truth value of $\theta(a_0,a_1)$ depends only on the labels of finitely many mixed observations. We call $t$ \emph{positive} if some admissible labels make $\theta(a_0,a_1)$ true, and \emph{negative} if some admissible labels make it false. Every $t$ is positive or negative, and we look for a $t$ that is both.

The set of all positive $t$ and the set of all negative $t$ are closed, because there are only finitely many possibilities for the labels that matter, each label is admissible for a closed set of numbers $t$, and the other mixed observations always have admissible labels. The number $1$ is positive. Indeed, a mixed observation has no source in $\M$, because every arrow that starts in $A$ or in $B$ stays there. So its label in $\M$ is admissible for $t=1$, and $\theta(a_0,a_1)$ is true in $\M$. The number $0$ is negative. Indeed, $\pi$ maps a mixed observation to an observation in $C\cup A$ that is contained neither in $C$ nor in $A$. This image has no source, and so it is accurate in $\M$. We give every mixed observation the label of its image. Then $\pi$ is an isomorphism from $A\cup B$ to the substructure $C\cup A$ of $\M$, and $\theta(a_2,a_0)$ is false in $\M$. Since $[0,1]$ is connected, there is a $t$ that is both positive and negative: for this $t$ some admissible labels make $\theta(a_0,a_1)$ true, and \emph{other} admissible labels make it false.

\emph{Step 3. The contradiction.} We fix such a $t$. For the mixed observations in $A\cup B$ we choose admissible labels that make $\theta(a_0,a_1)$ true. For the observations in $A\cup C$ that are contained neither in $A$ nor in $C$ we choose labels for which they are accurate with respect to $\rho_t$, such that $\theta(a_0,a_2)$ becomes false. This is possible: since $t$ is negative, there are admissible labels in $A\cup B$ that make $\theta(a_0,a_1)$ false, and by \ref{seg:sym} we can transport them with $\tau$. The two choices do not disturb each other, because an observation that is contained in $A\cup B$ and in $A\cup C$ is contained in $A$. We keep the structures on $A$ and on $B\cup C$. The remaining observations meet each of the sets $A\setminus D$, $B\setminus D$ and $C\setminus D$, and they get any labels for which they are accurate. By \ref{seg:pieces} we can apply Lemma~\ref{lem:glue} to the substructures $A$ and $B\cup C$ of $\M$, whose intersection is $D$, and to the random order $\rho_t$. We obtain tuples $a_0^*,a_1^*,a_2^*$ in $\M$ for which $\theta(a_0^*,a_1^*)$ and $\theta(a_1^*,a_2^*)$ are true, but $\theta(a_0^*,a_2^*)$ is false. This is a contradiction, because $\theta$ is transitive.
\end{proof}

\subsection{$T$ is NTP$_2$}\label{sub:ntp2}

Let $b$ satisfy one formula $\varphi(x;a_{i0})$ in each row $i$ of an array as in the definition of TP$_2$. We look for a row in which the random order does not distinguish the columns over $b$. Then we can choose the labels so that $\varphi(b;a_{ij})$ is true for all $j$, and this is a contradiction.

Why is there such a row? Suppose that in each of $m$ rows the joint distribution of $b$ and $a_{ij}$ depends on $j$. If we choose one of two columns in every row, then we have $2^m$ choices, but there are only polynomially many ways to insert $b$ into a linear order on the chosen elements. This alone does not exclude a small difference in every row, but the next lemma says more: for a fixed event the squares of the differences in $m$ rows add up to at most a constant times $\log(m+1)$. So for every $\delta>0$ only finitely many rows can show a difference of at least $\delta$. There are only countably many events to consider, and so one of uncountably many rows shows no difference at all. One point needs care: the linear order on the chosen elements also depends on the choice of the columns. But its distribution does not, if the rows are mutually indiscernible. This is the hypothesis of the lemma.

\begin{lemma}\label{lem:signs}
Let $\mu$ be a random order on a set $M$, and let $h,s,m\ge1$. Let $v$ be an $h$-tuple in $M$, and let $w_i^+$ and $w_i^-$ for $1\le i\le m$ be $s$-tuples in $M$. Suppose that the distribution of the order type of the concatenation $w_1^{\sigma_1}w_2^{\sigma_2}\cdots w_m^{\sigma_m}$ is the same for all choices of the signs $\sigma_i\in\{+,-\}$. Let $F$ be a set of order types of $(h+s)$-tuples, and let $p_i^+$ and $p_i^-$ be the probabilities that the order types of $vw_i^+$ and $vw_i^-$ belong to $F$. Then
\[
\sum_{i=1}^m(p_i^+-p_i^-)^2\le2h\log(2ms+2h).
\]
\end{lemma}

\begin{proof}
Let $\delta_i=p_i^+-p_i^-$, and let $B$ be the sum of all $\delta_i^2$. We choose the signs $\sigma_1,\dots,\sigma_m$ independently and with probability $\frac12$ each, and independently of them we choose an order on the set of all entries according to $\mu$. In formulas we regard the signs as numbers $1$ and $-1$. Let $e_i=1$ if the order type of $vw_i^{\sigma_i}$ belongs to $F$, and let $e_i=-1$ otherwise. For a given sign $\sigma_i$, the expected value of $e_i$ is $2p_i^{\sigma_i}-1$. So the expected value of $\sigma_ie_i$ is $\frac12(2p_i^+-1)-\frac12(2p_i^--1)=\delta_i$, and hence
\begin{equation}\label{eq:expect}
\mathbb E\Bigl(\sum_i\delta_i\sigma_ie_i\Bigr)=B .
\end{equation}

Let $o$ be the order type of $w_1^{\sigma_1}\cdots w_m^{\sigma_m}$. By hypothesis, $o$ is independent of the signs. How many vectors $e=(e_1,\dots,e_m)$ are possible if $o$ is given? The vector $e$ is determined by the order type of $vw_1^{\sigma_1}\cdots w_m^{\sigma_m}$, and we obtain this order type from $o$ if we insert the $h$ entries of $v$ one after the other. If there are already $q$ different elements, then there are $2q+1$ possibilities for the next entry: it is equal to one of them, or it lies in one of the $q+1$ gaps. So $e$ belongs to a set $D_o\subseteq\{1,-1\}^m$ that depends only on $o$ and has at most $K=(2ms+2h)^h$ elements. The vector $e$ itself can depend on the signs. But for a \emph{fixed} vector $e'\in D_o$ the numbers $\sigma_ie_i'$ are again independent random signs, also if $o$ is given, and we take the sum over all $e'\in D_o$. Hence, given $o$, the expected value of $\exp(\sum_i\delta_i\sigma_ie_i)$ is at most
\[
\sum_{e'\in D_o}\mathbb E\Bigl(\exp\sum_i\delta_i\sigma_ie_i'\Bigr)=\sum_{e'\in D_o}\,\prod_i\cosh\delta_i\le K\exp\bigl(\tfrac12B\bigr).
\]
Here we have used that $\cosh x\le\exp(\frac12x^2)$ for all real numbers $x$, as one sees from the power series. By \eqref{eq:expect} and Jensen's inequality, $\exp B\le K\exp(\frac12B)$. So $B\le2\log K$.
\end{proof}

A related estimate, for the Gaussian mean width of sets of vectors, is \cite[Lemmas 2.9 and 2.10]{BY}. Ben Yaacov uses it to prove that randomizations of theories without the independence property do not have it either \cite[Theorem~5.3]{BY}. The proof in \cite{CSOP} that Chernikov's example is NTP$_2$ also compares an exponential moment with the number of possible positions.

\begin{proposition}\label{prop:ntp2}
The theory $T$ is NTP$_2$.
\end{proposition}

\begin{proof}
Suppose that $\varphi(x;y)$ has TP$_2$. By quantifier elimination we may assume that $\varphi$ is quantifier-free.

\emph{Step 1. The array.} By compactness there are a number $k$ and an array of tuples $a_{ij}$ for $i<\omega_1$ and $j<\omega$ with the following properties. In every row, any $k$ of the formulas $\varphi(x;a_{ij})$ are inconsistent. If we choose one formula in each row, then the chosen formulas are consistent. By Ramsey's theorem and compactness we may assume that the rows are \emph{mutually indiscernible}: every row is indiscernible over the set of all entries of the other rows; see \cite[Lemma 1.2(2)]{Ch}. Let $b$ be a tuple that satisfies $\varphi(x;a_{i0})$ for all $i<\omega_1$.

\emph{Step 2. A row in which $b$ does not distinguish the columns.} We claim that there is an $i<\omega_1$ such that for all $h,s\ge1$ and all terms $t_1,\dots,t_h,u_1,\dots,u_s$ the distribution of the order type of
\begin{equation}\label{eq:terms}
(t_1(b),\dots,t_h(b),u_1(a_{ij}),\dots,u_s(a_{ij}))
\end{equation}
does not depend on $j$. We fix the terms, a set $F$ of order types of $(h+s)$-tuples, two columns $j^+$ and $j^-$, and a rational number $\delta>0$. We call a row $i$ \emph{bad} for these data if the probabilities that the order type of \eqref{eq:terms} belongs to $F$ differ by at least $\delta$ for $j=j^+$ and $j=j^-$. For $m$ different bad rows we apply Lemma~\ref{lem:signs} to $v=(t_1(b),\dots,t_h(b))$ and to the values of $u_1,\dots,u_s$ at the entries of these rows in the columns $j^+$ and $j^-$. Since the rows are mutually indiscernible, the type of a tuple that contains one entry from each of these rows does not depend on the columns. So the hypothesis of the lemma holds, because canonical maps transport the restrictions of $\mu$. We obtain $m\delta^2\le2h\log(2ms+2h)$, and this is false for large $m$. Hence only finitely many rows are bad for the given data. There are only countably many data, and so some row is never bad. This proves the claim.

\emph{Step 3. Intersections.} We fix a row $i$ as in Step~2 and write $a_j=a_{ij}$. Let $B=\gen b$ and $Y_j=\gen{a_j}$, and let $Y$ be the union and $C$ the intersection of all $Y_j$. By Lemma~\ref{lem:common} we have $Y_j\cap Y_l=C$ for all $j\ne l$. We claim that $B\cap Y_j\subseteq C$ for all $j$. Let $t(b)=u(a_j)$ for some terms $t$ and $u$. The order type of $(t(b),u(a_l))$ also says whether the two entries are equal, and this does not depend on the order that we choose. So by Step~2 we have $t(b)=u(a_l)$ for all $l$, and hence $t(b)\in C$.

\emph{Step 4. All columns at the same time.} For $j<\omega$ let $\theta_j\colon B\cup Y_0\to B\cup Y_j$ be the identity on $B$ and the canonical map on $Y_0$. By Step~3 this is a well-defined bijection. We copy the structure of $B\cup Y_0$: let $Z_j$ be the structure on the set $B\cup Y_j$ for which $\theta_j$ is an isomorphism from the substructure $B\cup Y_0$ of $\M$ to $Z_j$. Then $Z_j\in\K$, and $\varphi(b;a_j)$ is true in $Z_j$, because $\varphi(b;a_0)$ is true in $\M$. By Step~2, $\theta_j$ transports the restriction of $\mu$ to $B\cup Y_0$ to the restriction of $\mu$ to $B\cup Y_j$. So the random order of $Z_j$ is the restriction of $\mu$. Only the labels of observations that contain points of both $B$ and $Y_j$ may be different from those in $\M$.

We apply Lemma~\ref{lem:glue} to all $Z_j$, to the substructure $Y$ of $\M$, and to the restriction of $\mu$ to $B\cup Y$. For $j\ne l$ the intersection of $Z_j$ and $Z_l$ is $B\cup C$, and the intersection of $Z_j$ and $Y$ is $Y_j$. On these sets all structures agree with $\M$, because $\theta_j$ is the identity on $B\cup C$ and the canonical map on $Y_0$. We obtain a map $\iota\colon B\cup Y\to\M$. Let $b^*$ and $a_j^*$ be the images of $b$ and $a_j$. Then $\varphi(b^*;a_j^*)$ is true for all $j<\omega$. But $Y$ is a substructure of $\M$, and so $(a_j^*)_{j<\omega}$ has the same type as $(a_j)_{j<\omega}$. Hence any $k$ of the formulas $\varphi(x;a_j^*)$ are inconsistent. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The theorem follows from Propositions~\ref{prop:theory}, \ref{prop:tree}, \ref{prop:nsop} and~\ref{prop:ntp2}.
\end{proof}

\subsection{One binary relation}\label{sub:binary}

\begin{corollary}\label{cor:binary}
There is a complete theory in the language with a single binary relation symbol that is NSOP and NTP$_2$, but not simple.
\end{corollary}

\begin{proof}
Let $T_E$ be the theory of the structure that consists of the universe of $\M$ and the binary relation defined by $E_1(x,y)$. By compactness, a formula has the strict order property, TP$_2$ or the tree property if and only if the corresponding finite configurations of all sizes exist. So it does not matter whether we consider a formula in the language of $T_E$ or the corresponding $L$-formula in $T$. Hence $T_E$ is NSOP and NTP$_2$, and by Proposition~\ref{prop:tree} it is not simple.
\end{proof}

We do not claim that $T_E$ has quantifier elimination.

\section{NTP$_2$ theories that are not simple have $\mathrm{SOP}_n$}\label{sec:finite}

In this section and the next one we prove Theorem~\ref{thm:B}. We regard a formula $R(x;y)$, in which $x$ and $y$ have the same length, as a directed graph on the tuples of this length. Infinite forward chains and closed walks for $R$ were defined in Subsection~\ref{sub:question}. In a directed graph a \emph{walk} with $m$ edges from $x$ to $y$ consists of vertices $x=c_0,\dots,c_m=y$, possibly with repetitions, such that there is an edge from $c_i$ to $c_{i+1}$ for all $i<m$.

One direction of the theorem is known: a theory with $\mathrm{SOP}_n$ is not simple \cite[Claims 2.6 and 2.7]{She96}. One can see this as follows. Let $R$ have an infinite forward chain $(a_i)$ and no closed walk of length $n$, and let $R'(x;y)$ say that $R(x;y)$ holds and that there is a walk with $n-2$ edges from $x$ to $y$. The members $a_0,a_{n-2},a_{2(n-2)},\dots$ of the chain form an infinite forward chain for $R'$, and by compactness there is also a chain that is indexed by $\Q$. But $R'$ has no directed triangle, because we could replace one of its edges by a walk with $n-2$ edges. So the intervals in Subsection~\ref{sub:three}, with $R'$ in place of $E$, give the tree property. The following remains to be proved.

\begin{proposition}\label{prop:cycles}
Let $T$ be a complete NTP$_2$ theory that is not simple. Then $T$ has $\mathrm{SOP}_n$ for every $n\ge3$.
\end{proposition}

\subsection{The idea}\label{sub:idea}

First let $R$ be a relation with an infinite forward chain $(v_i)$ and no directed triangle, that is, no closed walk of length $3$, and fix a tuple $b$, for example a member of the chain. We cannot have $R(b;v_i)$ and $R(v_j;b)$ with $i<j$, because $b,v_i,v_j$ would form a directed triangle. Let us say that $b$ sees $v$ in the colour $p_0$ if $R(v;b)$ holds, and in the colour $q_0$ if $R(b;v)$ holds. Then along the chain $q_0$ never comes before $p_0$.

If an NTP$_2$ theory is not simple, then we find a weaker form of this obstruction: an indiscernible sequence and a tuple $b$ that sees infinite pieces of it, called blocks, in two colours $p_0$ and $q_0$ that cannot alternate arbitrarily often. So $p_0$ may come back after $q_0$, but the number of changes is bounded. From this we construct a relation with an infinite forward chain and no closed walk of length $n$. Its vertices are copies of a block, and an edge has the type of two consecutive blocks between some fixed outer blocks. Let $Q$ be the set of all colours that can alternate arbitrarily often with $q_0$. In a closed walk of length $n$ we can move the first edge so that it goes from the colour $p_0$ to a colour in $Q$. Then $n-1$ steps are left to get back to $p_0$. A direct step back would add one more alternation between $p_0$ and $Q$ to those that we see in the outer blocks. So we choose outer blocks with as many alternations as possible. Next we consider all colours from which $p_0$ can be reached in one step, and we prevent in the same way that a step leads from $Q$ to one of them. After $n-1$ rounds there is no way back.

So we have to know when two colours can alternate arbitrarily often. This is answered by Lemmas~\ref{lem:equivalence} and~\ref{lem:repeat}, which are proved in Section~\ref{sec:mixing}. NTP$_2$ is used only there and in Proposition~\ref{prop:start}, where we find $p_0$ and $q_0$.

\subsection{Blocks and colours}\label{sub:colours}

From now on, $T$ is a complete NTP$_2$ theory in a language $L$ with monster model $\M$. We choose a complete theory $T'\supseteq T$ with Skolem functions, also of arity $0$, in a language $L'\supseteq L$, and an infinite $L'$-indiscernible sequence of finite tuples in a model of $T'$. For every small linear order $J$ there is, by compactness, a sequence $(a_t)_{t\in J}$ whose finite increasing subsequences have the same $L'$-types as those of the chosen sequence. Let $H(J)$ be the family of the elements $\tau(a_{t_1},\dots,a_{t_m})$ for all $L'$-terms $\tau$ and all $t_1<\dots<t_m$ in $J$ with $m\ge0$. We say that this entry of $H(J)$ \emph{uses} the indices $t_1,\dots,t_m$. Different entries may be equal as elements. The entries form an elementary submodel. This is why we use Skolem functions: every set of indices gives us a model, and Section~\ref{sec:mixing} uses forking over models.

From here on we work in $\M$ and in the language $L$, and the terms of $L'$ are only names for the entries. A \emph{copy of $H(J)$} is a family $A$ in $\M$ with the same $L$-type as $H(J)$. Its entries form an elementary submodel of $\M$, which we also denote by $A$. For $I\subseteq J$ let $A(I)$ be the family of the entries that use only indices in $I$. The entries of $A(I_1\cup I_2)$ that use indices from both sets, for example an entry $\tau(a_i,a_j)$ with $i\in I_1$ and $j\in I_2$, are in general not determined by $A(I_1)$ and $A(I_2)$. An isomorphism $I\to I'$ of linear orders gives a bijection between the entries of $H(I)$ and those of $H(I')$, and we always use it when we compare types. Indiscernibility gives two rules.
\begin{enumerate}[label=(H\arabic*)]
\item\label{H:move} Let $A$ and $A'$ be copies of $H(J)$ and $H(J')$. If $I\subseteq J$ and $I'\subseteq J'$ are isomorphic, then $A(I)$ and $A'(I')$ have the same type.
\item\label{H:extend} If $I\subseteq J$, then every copy of $H(I)$ is a part of a copy of $H(J)$.
\end{enumerate}
We fix a number $\ell$, and $b$ always denotes a tuple of length $\ell$ in $\M$.

\begin{definition}\label{def:colour}
A \emph{colour} is a sequence $r=(r_m)_{m<\omega}$ of types for which there are $b$ and a copy $A$ of $H(\omega)$ such that $\tp(b,A(I))=r_m$ for all $m$ and all sets $I\subseteq\omega$ with $m$ elements. Let $X$ be the set of all colours. For any linear order $J$, a copy $A$ of $H(J)$ \emph{has the colour} $r\in X$ \emph{over $b$} if $\tp(b,A(I))=r_m$ for all $m$ and all sets $I\subseteq J$ with $m$ elements.
\end{definition}

So $b$ does not distinguish between sets of indices of the same size. If $J$ is infinite, then $A$ has a colour over $b$ if and only if $\tp(b,A(I))$ depends only on the size of the finite set $I$. If $J$ is finite, then these types also have to extend to a colour, and this colour need not be unique. We give $X$ the topology that it has as a set of sequences of types. For fixed $J$, the types $\tp(b,A)$ of all $b$ and all copies $A$ of $H(J)$ form a compact space. For an infinite set $I\subseteq J$ it is a closed condition that $A(I)$ has a colour over $b$, because it only says that certain types are equal, and this colour depends continuously on $\tp(b,A)$. So $X$ is compact ($I=J=\omega$). We shall often use this remark.

A \emph{word} is a finite sequence $r_1r_2\cdots r_h$ of colours. It is \emph{realized} if there are infinite linear orders $I_1,\dots,I_h$, a tuple $b$ and a copy $A$ of $H(I_1+\dots+I_h)$ such that $A(I_j)$ has the colour $r_j$ over $b$ for all $j\le h$. Here $I_1+\dots+I_h$ is the ordered sum with $I_1$ on the left, and the sets $I_j$ are the \emph{blocks}. By compactness, we can then take any other linear orders as blocks.
\begin{enumerate}[label=(W\arabic*)]
\item\label{W:sub} If we delete letters of a realized word, then we obtain a realized word.
\item\label{W:closed} By the remark, the realized words of length $h$ are closed in $X^h$.
\end{enumerate}
If a word is realized, then we know how each single block looks from $b$, but not how the union of two blocks looks from $b$, not even if they have the same colour. For example, let $b$ and $A$ realize the word $pqpq$ with the blocks $I_1,I_2,I_3,I_4$, and let $i\in I_1$ and $j\in I_3$. Then $\tp(b,A(\{i\}))=\tp(b,A(\{j\}))=p_1$. But we do not know whether $\tp(b,A(\{i,j\}))=p_2$, because this type also speaks about entries that use both indices. The following notion is stronger.

\begin{definition}\label{def:mixed}
Two colours $p$ and $q$ \emph{can be mixed} if there are $b$ and a copy $A$ of $H(\omega)$ such that $A(\{0,2,4,\dots\})$ has the colour $p$ over $b$ and $A(\{1,3,5,\dots\})$ has the colour $q$ over $b$.
\end{definition}

So here $\tp(b,A(\{i,j\}))=p_2$ for all even numbers $i<j$. If a finite linear order is divided into two sets, then it can be embedded into $\omega$ such that the first set goes to even numbers and the second one to odd numbers. So by compactness we have the following.
\begin{enumerate}[label=(C\arabic*)]
\item\label{M:mix} Suppose that $p$ and $q$ can be mixed, and let a linear order $J$ be divided into two sets $J_0$ and $J_1$. Then there are $b$ and a copy $A$ of $H(J)$ such that $A(J_0)$ and $A(J_1)$ have the colours $p$ and $q$ over $b$.
\end{enumerate}

The next two lemmas are the heart of the proof. The first one says that mixing is transitive. The second one overcomes the loss of information that we have seen in the word $pqpq$. It does not follow from compactness alone, because an alternation of $p$ and $q$ on many blocks says nothing about the union of the blocks with the same colour.

\begin{lemma}\label{lem:equivalence}
The relation ``$p$ and $q$ can be mixed'' is an equivalence relation on $X$, and it is closed in $X^2$.
\end{lemma}

\begin{lemma}\label{lem:repeat}
Let $p,q\in X$. If the word $(pq)^k=pqpq\cdots pq$ is realized for every $k\ge1$, then $p$ and $q$ can be mixed.
\end{lemma}

Both are proved in Section~\ref{sec:mixing}. Here is a first consequence.

\begin{lemma}\label{lem:alternation}
Let $F$ and $G$ be nonempty closed subsets of $X$ such that no colour in $F$ can be mixed with a colour in $G$. Then there is a number $k$ such that no word $s_1t_1\cdots s_kt_k$ with all $s_i\in F$ and all $t_i\in G$ is realized.
\end{lemma}

\begin{proof}
Let $s\in F$ and $t\in G$. By Lemma~\ref{lem:repeat} there is a number $l$ such that $(st)^l$ is not realized. By \ref{W:closed}, the pair $(s,t)$ has a neighbourhood $U$ in $F\times G$ such that no word $s_1t_1\cdots s_lt_l$ with $(s_i,t_i)\in U$ for all $i\le l$ is realized. Since $F\times G$ is compact, finitely many of these neighbourhoods cover it, say $U_1,\dots,U_h$ with the numbers $l_1,\dots,l_h$. Let $k=l_1+\dots+l_h$, and suppose that a word $s_1t_1\cdots s_kt_k$ as in the lemma is realized. Then there is a $j$ such that at least $l_j$ of the pairs $(s_i,t_i)$ belong to $U_j$. By \ref{W:sub}, the word that consists of $l_j$ such pairs is realized, too. This contradicts the choice of $U_j$.
\end{proof}

\subsection{Two colours that cannot be mixed}\label{sub:twocolours}

A formula $\varphi(x;a)$ \emph{$k$-divides} over a set $C$ if there is a $C$-indiscernible sequence $(y_l)_{l<\omega}$ with $y_0=a$ such that $(\varphi(x;y_l))_{l<\omega}$ is $k$-inconsistent, and it \emph{divides} over $C$ if it $k$-divides over $C$ for some $k\ge2$. By Ramsey's theorem and compactness, $\varphi(x;a)$ $k$-divides over $C$ if and only if
\begin{enumerate}[label=(D\arabic*)]
\item\label{D:finite} for every formula $\psi$ in $\tp(a/C)$ and every $N$ there are solutions $y_1,\dots,y_N$ of $\psi$ such that $(\varphi(x;y_l))_{1\le l\le N}$ is $k$-inconsistent.
\end{enumerate}
For fixed $k$ these are first-order conditions. With them we can keep $k$-dividing over the whole past when we pass to an indiscernible sequence.

\begin{proposition}\label{prop:start}
Suppose that $T$ is not simple. Then $T'$, the indiscernible sequence and $\ell$ can be chosen such that there are colours $p_0$ and $q_0$ for which the word $p_0q_0$ is realized, but $p_0$ and $q_0$ cannot be mixed.
\end{proposition}

In the proof we go up a branch of a tree that shows the tree property, and we choose solutions on the way. Then we pass to an indiscernible sequence of pairs $(a_i,c_i)$ of a parameter and a solution, and we take $b=a_0$. The formula $\varphi(x;b)$ divides over the earlier pairs, but it is satisfied by all later solutions. So $b$ sees the earlier and the later pairs in two different ways. By a theorem of Kaplan and Simon, Fact~\ref{fact:ntp2}\ref{fact:alternation}, these cannot alternate.

The main point is the choice of the branch. The formula at a node has to divide over all earlier parameters and all earlier \emph{solutions}. For a branch that is fixed in advance this can fail: if $x$ has enough coordinates that do not occur in $\varphi$ to store the next parameter tuple $a$ of the branch, then a solution can contain $a$, and a consistent formula $\varphi(x;a)$ does not divide over a set that contains $a$. So we choose the branch and the solutions together.

\begin{proof}
Since $T$ is not simple, there are a formula $\varphi(x;y)$, a number $k\ge2$ and tuples $a_\eta$ for $\eta\in\omega^{<\omega}$ such that $(\varphi(x;a_{\eta i}))_{i<\omega}$ is $k$-inconsistent for every $\eta$, and $\{\varphi(x;a_{\sigma|n}) : n<\omega\}$ is consistent for every branch $\sigma$. We choose any $T'$. By compactness, we may assume that these tuples lie in a model of $T'$, and that the tree is $\lambda^{<\omega}$ for a cardinal $\lambda$ that is larger than the number of types of tuples over a countable set. Now we go up in this tree, starting with a successor of the root, and construct pairs $d_i=(a_i,c_i)$ for $i<\omega$, where $a_i$ is the parameter at the node that we reach in step $i$, such that
\begin{enumerate}[label=(\roman*)]
\item\label{start:true} $\varphi(c_j;a_i)$ holds for all $i\le j$, and
\item\label{start:divides} $\varphi(x;a_i)$ $k$-divides over $\{d_j : j<i\}$ for all $i$.
\end{enumerate}
Suppose that we have $d_j$ for all $j<i$. By the choice of $\lambda$, infinitely many successors of the last node have parameters with the same type over ${\{d_j : j<i\}}$. We go on to one of these nodes, and so $a_i$ is one of these parameters. Then \ref{start:divides} holds by \ref{D:finite}, because the instances of $\varphi$ at the successors of a node are $k$-inconsistent. Since $a_0,\dots,a_i$ lie on one branch, some tuple $c_i$ satisfies $\varphi(x;a_j)$ for all $j\le i$.

By Ramsey's theorem and compactness, there is an $L'$-indiscernible sequence $(d_i)_{i\in\Q}$ in a model of $T'$ that satisfies all formulas which hold for all increasing subsequences of $(d_i)_{i<\omega}$. It satisfies \ref{start:true}. It also satisfies \ref{start:divides}, where dividing refers to the language $L$ as before. Indeed, for given $\psi$ and $N$, the condition \ref{D:finite} on $a_i$ and $C=\{d_j : j<i\}$ says that
\[
\psi(a_i;\bar d)\ \longrightarrow\ \exists y_1\dots y_N\Bigl(\bigwedge_{l}\psi(y_l;\bar d)\wedge\bigwedge_{E}\neg\exists x\bigwedge_{l\in E}\varphi(x;y_l)\Bigr)
\]
for all increasing sequences $\bar d$ of earlier pairs, where $E$ runs through the subsets of $\{1,\dots,N\}$ with $k$ elements. This is a formula about $a_i$ and finitely many earlier pairs.

We use this sequence to define $H(J)$, and we let $\ell$ be the length of $y$. Let $A$ be a copy of $H(\Q)$ with the pairs $d_i=(a_i,c_i)$, and let $b=a_0$. By \ref{H:move}, the part of $A$ with the negative indices has a colour $p_0$ over $b$, and the part with the positive indices has a colour $q_0$ over $b$. So $p_0q_0$ is realized. Suppose that $p_0$ and $q_0$ can be mixed, as witnessed by $b'$ and a copy $A'$ of $H(\omega)$ with the pairs $(a_i',c_i')$. By \ref{start:true} for $j>0$, $\varphi(c_i';b')$ holds for all odd $i$. By \ref{start:divides}, $\varphi(x;b)$ divides over $\{c_{s_0},c_{s_1},\dots\}$ for every sequence $s_0<s_1<\cdots<0$ in $\Q$. Since $(b,c_{s_0},c_{s_1},\dots)$ and $(b',c_0',c_2',c_4',\dots)$ have the same type, $\varphi(x;b')$ divides over $\{c_i' : i\text{ even}\}$. Since $(c_i')_{i<\omega}$ is indiscernible, this contradicts Fact~\ref{fact:ntp2}\ref{fact:alternation}.
\end{proof}

\subsection{Blocking the way back}\label{sub:blocking}

Assume that $T$ is not simple. We fix $T'$, the sequence, $\ell$, $p_0$ and $q_0$ as in Proposition~\ref{prop:start}, and we let $Q$ be the set of all colours that can be mixed with $q_0$. By Lemma~\ref{lem:equivalence}, $Q$ is closed, it does not contain $p_0$, and no colour outside $Q$ can be mixed with a colour in $Q$.

\begin{definition}\label{def:arrow}
A word $W$ is \emph{allowed} if the word $p_0qW$ is realized for some $q\in Q$. For an allowed word $W$ we write $r\to_Ws$ if the word $p_0rsqW$ is realized for some $q\in Q$. Let $F_m(W)$ be the set of all colours $r$ for which there is a walk $r=r_0\to_Wr_1\to_W\cdots\to_Wr_j=p_0$ with $j\le m$.
\end{definition}

The blocks of $r$ and $s$ will be the two ends of an edge of the new graph. The other blocks are its surroundings, and $W$ is the part of them that we can still choose. The empty word is allowed. The relation $\to_W$ is closed in $X^2$, because it is a projection of a closed subset of $X^2\times Q$. So the sets $F_m(W)$ are closed. If we put more letters on the left of $W$, then we can only lose arrows by \ref{W:sub}, and so $F_m(UW)\subseteq F_m(W)$.

\begin{proposition}\label{prop:block}
For every $m\ge0$ there is an allowed word $W$ with $F_m(W)\cap Q=\varnothing$.
\end{proposition}

\begin{proof}
We use induction on $m$. For $m=0$ we take the empty word, because $F_0(W)=\{p_0\}$. Now suppose that $F_m(W)\cap Q=\varnothing$. Then no colour in $F_m(W)$ can be mixed with a colour in $Q$. So by \ref{W:sub} and Lemma~\ref{lem:alternation} there is a largest number $k\ge0$ for which there are $s_1,\dots,s_k\in F_m(W)$ and $t_1,\dots,t_k\in Q$ such that the word $W'=s_1t_1\cdots s_kt_k\,W$ is allowed; here $k=0$ is possible, because $W$ is allowed. We fix such a word and claim that $F_{m+1}(W')\cap Q=\varnothing$.

Suppose that $r\in F_{m+1}(W')\cap Q$. Since $r\ne p_0$, there is an $s\in F_m(W')\subseteq F_m(W)$ with $r\to_{W'}s$. So the word $p_0\,r\,s\,q\,W'$ is realized for some $q\in Q$. Here $r$ belongs to $Q$. So $r$ can play the role of the letter $q$ in the definition of an allowed word, and the word $s\,q\,W'$ is allowed. But it begins with the $k+1$ pairs $(s,q),(s_1,t_1),\dots,(s_k,t_k)$ from $F_m(W)\times Q$. This contradicts the choice of $k$.
\end{proof}

\subsection{From colours to a formula}\label{sub:formula}

The relation $\to_W$ is a graph on colours. Now we define a graph $\Pi$ on blocks, without mentioning $b$. Every edge of a closed walk for $\Pi$ will give an arrow between the colours of its ends.

\begin{proof}[Proof of Proposition~\ref{prop:cycles}]
Let $n\ge3$. By Proposition~\ref{prop:block} there is an allowed word $W=w_1\cdots w_h$ with $F_{n-1}(W)\cap Q=\varnothing$. So there are $q\in Q$, a tuple $b$ and a copy $A$ of some $H(K)$ that realize the word $p_0qW$. We take blocks of the order type $\omega+\omega$ for $p_0$ and $q$, cut them into two halves, and write
\[
K=O+I+I'+O'+K_1+\dots+K_h .
\]
Over $b$, the part $A(O\cup I)$ has the colour $p_0$, the part $A(I'\cup O')$ has the colour $q$, and $A(K_j)$ has the colour $w_j$. Let $J=K\setminus(I\cup I')$ be the set of the outer indices, and let $B=A(J)$.

\emph{Step 1. The new relation.} Its vertices are the copies $Y$ of $H(\omega)$, and its edges are given by the type $\Pi(Y;Y')$ of $(A(I),A(I'))$ over $B$. The tuple $b$ does not occur in it. There is an infinite forward chain for $\Pi$: by \ref{H:extend}, $B$ is a part of a copy $A^*$ of $H(K^*)$, where $K^*$ consists of $J$ and of infinitely many copies $I_0<I_1<I_2<\cdots$ of $\omega$ in the gap between $O$ and $O'$. By \ref{H:move}, the blocks $A^*(I_i)$ form a forward chain.

\emph{Step 2. There is no closed walk of length $n$.} Suppose that $\Pi(Y_i;Y_{i+1})$ holds for all $i<n$, where $Y_n=Y_0$. By an automorphism over $B$ we may assume that $Y_0=A(I)$ and $Y_1=A(I')$. Now we look at the walk from $b$. Over $b$, the block $Y_0$ has the colour $p_0$, and $Y_1$ has the colour $q$.

We may assume that the blocks $Y_2,\dots,Y_{n-1}$ have colours over $b$, too. To see this, we keep $B$, $b$, $Y_0$ and $Y_1$ fixed and look for blocks $Y_2',\dots,Y_{n-1}'$ such that all edges of the walk remain edges and such that $b$ does not distinguish between sets of indices of the same size in $Y_i'$. By compactness it suffices to satisfy finitely many of these conditions. For an infinite set $S\subseteq\omega$ we can regard $Y_i(S)$ as a copy of $H(\omega)$. If we replace $Y_i$ by $Y_i(S)$, then both edges at $Y_i$ remain edges by \ref{H:move}, because every edge is an image of $(A(I),A(I'))$ under an automorphism over $B$. By Ramsey's theorem we can choose $S$, for every $i\ge2$, such that $Y_i(S)$ satisfies the finitely many conditions on $b$.

Let $r_i$ be the colour of $Y_i$ over $b$ for $i<n$, and let $r_n=r_0$. So $r_0=p_0$ and $r_1=q$. We claim that $r_i\to_Wr_{i+1}$ for all $i<n$. Since $\Pi(Y_i;Y_{i+1})$ holds, there is an automorphism that maps $A(I)$ to $Y_i$ and $A(I')$ to $Y_{i+1}$ and fixes the outer blocks in $B$. It may move $b$. It maps the whole family $A$ to a copy $A'$ of $H(K)$, and $A'$ also contains the entries that use indices from both ends of the edge. We read the colours of the blocks of $A'$ over the original tuple $b$: the blocks $O,I,I',O',K_1,\dots,K_h$ have the colours $p_0,r_i,r_{i+1},q,w_1,\dots,w_h$, because the outer blocks have not changed. So the word $p_0r_ir_{i+1}qW$ is realized by $b$ and $A'$, and this proves the claim. Hence $q=r_1\to_W\cdots\to_Wr_n=p_0$ is a walk of $n-1$ arrows, and $q\in F_{n-1}(W)\cap Q$, a contradiction.

\emph{Step 3. One formula.} By Step~2 the union of the types $\Pi(Y_i;Y_{i+1})$ for $i<n$, with $Y_n=Y_0$, is inconsistent. By compactness, finitely many formulas from this union are inconsistent together. Each of them belongs to one of the $n$ edges. We write each of them as a formula in $\Pi(Y;Y')$, with variables that do not depend on the edge, and let $\pi$ be their conjunction. Then $\pi$ has no closed walk of length $n$. We regard it as a formula $\pi(y;y';c)$, where $y$ and $y'$ are finite tuples of variables for the same entries of $Y$ and $Y'$, and $c$ is a finite tuple in $B$. The corresponding parts of the blocks $A^*(I_i)$ form an infinite forward chain. To remove the parameters, let $R(yz;y'z')$ say that $z=z'$, that $\pi(y;y';z)$ holds, and that $\pi(\cdot\,;\cdot\,;z)$ has no closed walk of length $n$. Then $R$ has no closed walk of length $n$, and if we add $c$ to all members of the chain, then we obtain an infinite forward chain for $R$. So $T$ has $\mathrm{SOP}_n$.
\end{proof}

\section{The two lemmas on mixing}\label{sec:mixing}

We now prove Lemmas~\ref{lem:equivalence} and~\ref{lem:repeat} in the notation of Subsection~\ref{sub:colours}. The main tool is Fact~\ref{fact:ntp2}\ref{fact:amalgamation}, a theorem of Simon. It allows us to replace some parameters of a type that does not fork over a model. We move finitely many indices at once for the first lemma, and one by one for the second.

\subsection{Forking over models}\label{sub:forking}

Let $M$ be a small elementary submodel of $\M$, and let $a$ and $c$ be tuples, possibly infinite. A formula \emph{forks} over $M$ if it implies a finite disjunction of formulas that divide over $M$. We write $c\ind_Ma$ if no formula in $\tp(c/Ma)$ forks over $M$, and $a\equiv_Ma'$ if $\tp(a/M)=\tp(a'/M)$. If $c\ind_Ma$, then $c\ind_Ma_0$ for every tuple $a_0$ in $Ma$, and $c\ind_Na$ for every elementary submodel $N$ with $M\subseteq N\subseteq Ma$. If $\tp(c/Ma)$ is \emph{finitely satisfiable} in $M$, that is, if every formula in it is satisfied by a tuple in $M$, then $c\ind_Ma$. We also use four theorems.

\begin{fact}\label{fact:ntp2}
Let $T$ be a complete NTP$_2$ theory, let $\varphi(x;y)$ be a formula without parameters, and let $M$ be a small elementary submodel of $\M$.
\begin{enumerate}[label=(\roman*)]
\item\label{fact:resilient} Let $(u_i)_{i\in\mathbb Z}$ be an indiscernible sequence such that $\{\varphi(x;u_i) : i\in\mathbb Z\}$ is consistent. Then $\varphi(x;u_0)$ does not divide over $\{u_i : i\ne0\}$.
\item\label{fact:alternation} Let $(a_i)_{i<\omega}$ be an indiscernible sequence such that $\varphi(x;b)$ divides over $\{a_i : i\text{ even}\}$. Then $\varphi(a_i;b)$ holds only for finitely many $i$.
\item\label{fact:dividing} If a formula $\varphi(x;b)$ forks over $M$, then it divides over $M$.
\item\label{fact:amalgamation} Let $a,c,e,e'$ be tuples, possibly infinite, such that $c\ind_Mae$ and $e\equiv_Me'$, and such that $a\ind_Me'$ or $e'\ind_Ma$. Then there is a tuple $c'$ with $c'\ind_Mae'$, $c'a\equiv_Mca$ and $c'e'\equiv_Mce$.
\end{enumerate}
\end{fact}

Part \ref{fact:resilient} says that $T$ is \emph{resilient} \cite[Definition 4.8 and Lemma 4.10(iii)]{BYC}. That NTP$_2$ theories have this property is a theorem of Chernikov \cite{Res}, which we prove in Appendix~\ref{sec:resilience}.
Part \ref{fact:alternation} is \cite[Theorem 4.4]{KS}. There $T$ has to be $\omega$-resilient, and this follows from \ref{fact:resilient} by \cite[Remark 4.2(2)]{KS}. Part \ref{fact:dividing} is \cite[Theorem 1.1]{CK}. Part \ref{fact:amalgamation} is \cite[Corollary 2.3]{Si}, where $M$ may be any extension base and $e$ and $e'$ have the same Lascar strong type. Models are extension bases, and over a model tuples with the same type have the same Lascar strong type. For infinite tuples one uses compactness: the tuple $c'$ has to realize two given types and to avoid all formulas over $Mae'$ that fork over $M$, and finitely many of these conditions concern only finite tuples.

\subsection{Mixing is transitive}\label{sub:transitive}

If $p$ and $r$ can both be mixed with $q$, then we put points of the colours $p$ and $r$ into the gaps of one sequence of colour $q$, first separately and then together. This needs the following independence.

\begin{lemma}\label{lem:independent}
Suppose that $p$ and $q$ can be mixed. Let $D$ and $D'$ be disjoint finite subsets of $\Q$, and let $J=\Q\setminus(D\cup D')$. Then there are $b$ and a copy $A$ of $H(\Q)$ such that, over $b$, the part $A(D)$ has the colour $p$ and the part $A(J\cup D')$ has the colour $q$, and such that $A(D)\ind_{A(J)}b\,A(D')$.
\end{lemma}

\begin{proof}
We order $\Q\times\{0,1\}$ lexicographically. By \ref{M:mix}, Ramsey's theorem and compactness there are $b$ and a copy $A^*$ of $H(\Q\times\{0,1\})$ such that over $b$ the part $A^*(\Q\times\{0\})$ has the colour $q$, the part $A^*(\Q\times\{1\})$ has the colour $p$, and
\begin{equation}\label{eq:pairs}
\tp(b,A^*(S\times\{0,1\}))=\tp(b,A^*(S'\times\{0,1\}))
\end{equation}
for all finite sets $S,S'\subseteq\Q$ of the same size. Here we apply Ramsey's theorem to the whole families $A^*(S\times\{0,1\})$, which also contain the entries that use several points of $S$. Let $A$ be the copy of $H(\Q)$ that we obtain from $A^*$ if we use the index $(t,1)$ for $t\in D$ and the index $(t,0)$ for all other $t\in\Q$. Then $A(D)$ and $A(J\cup D')$ have the right colours over $b$.

Suppose that the independence fails, and let $M=A(J)$. By Fact~\ref{fact:ntp2}\ref{fact:dividing} a finite part $d$ of $A(D)$ satisfies a formula $\chi(x;b,e,g)$ that divides over $M$, where $e$ and $g$ are finite parts of $A(D')$ and of $M$. Let $J_0\subseteq J$ be a finite set that contains all indices used by $g$. We choose pairwise disjoint open intervals $U_t$ around the points $t\in D$ that contain no point of $J_0\cup D'$, and points $t^0<t^1<t^2<\cdots$ in $U_t\setminus\{t\}$. These points belong to $J$. Let $d_i$ be obtained from $d$ if we replace every index $(t,1)$ by $(t^i,0)$ for even $i$, and by $(t^i,1)$ for odd $i$. By \ref{H:move}, the sequence $(d_i)_{i<\omega}$ is indiscernible. If $i$ is even, then $d_i$ is a tuple in $M$. If $i$ is odd, then $\chi(d_i;b,e,g)$ holds by \eqref{eq:pairs}, because the points $t^i$ have the same relative order as the points $t$, both among themselves and with respect to $J_0\cup D'$. Since $\chi(x;b,e,g)$ divides over $M$, it also divides over $\{d_i : i\text{ even}\}$. This contradicts Fact~\ref{fact:ntp2}\ref{fact:alternation}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:equivalence}]
Every colour can be mixed with itself, the relation is symmetric by \ref{M:mix}, and it is closed by the remark after Definition~\ref{def:colour}. For transitivity, suppose that $p$ and $q$ can be mixed and that $r$ and $q$ can be mixed. By compactness it suffices to find, for all disjoint finite sets $D,D'\subseteq\Q$, a tuple $b$ and a copy of $H(D\cup D')$ whose parts for $D$ and $D'$ have the colours $p$ and $r$ over $b$. Let $J=\Q\setminus(D\cup D')$.

Lemma~\ref{lem:independent} for $p,q,D,D'$ gives $b$ and $A$. The same lemma for $r,q,D',D$ gives $b'$ and $A'$ such that over $b'$ the part $A'(D')$ has the colour $r$ and $A'(J)$ has the colour $q$, and such that $A'(D')\ind_{A'(J)}b'$. Now $A(J)$ has the colour $q$ over $b$, and $A'(J)$ has the same colour over $b'$. Every entry uses only finitely many indices, and so the whole families $(b,A(J))$ and $(b',A'(J))$ have the same type. By an automorphism we may assume that $b'=b$ and $A'(J)=A(J)$. Let $M=A(J)$, $d=A(D)$, $e=A(D')$ and $e'=A'(D')$.

Over $b$, the tuple $d$ has the colour $p$ and $e'$ has the colour $r$, but we do not know how $d$ and $e'$ fit together. On the other hand, $d$ and $e$ are parts of one copy. We have $d\ind_Mbe$ and $e'\ind_Mb$, and $e\equiv_Me'$ by \ref{H:move}. So we can apply Fact~\ref{fact:ntp2}\ref{fact:amalgamation} with $c=d$ and $a=b$. Here we use the second alternative, $e'\ind_Ma$. We obtain a tuple $d'$ with $d'b\equiv_Mdb$ and $d'e'\equiv_Mde$. Hence $d'$ has the colour $p$ over $b$, and some automorphism maps $d$ to $d'$ and $e$ to $e'$. The image of $A(D\cup D')$ is as required.
\end{proof}

\subsection{Alternating words}\label{sub:alternating}

Now suppose that $(pq)^k$ is realized for every $k$. We take one block $F$ of colour $q$ and, on its right, points $t_1<\dots<t_m$ of one block of colour $p$. We cut $F$ into blocks $F_1<\dots<F_m$ and move the points $t_j$ into the gaps. For $m=3$ we go through the following orders.
\[
\begin{array}{rcccccc}
K_0\qquad & F_1 & F_2 & F_3 & t_1 & t_2 & t_3\\[2pt]
K_1\qquad & t_1 & \underline{F_1} & F_2 & F_3 & t_2 & t_3\\[2pt]
K_2\qquad & t_1 & \underline{F_1} & t_2 & \underline{F_2} & F_3 & t_3\\[2pt]
K_3\qquad & t_1 & \underline{F_1} & t_2 & \underline{F_2} & t_3 & \underline{F_3}
\end{array}
\]
All the time, $b$ has to see all points $t_j$ together in the colour $p$ and all of $F$ in the colour $q$. The other blocks are a base over which $b$ is independent from $F$ and the points $t_j$. In order to move the next point we need points of the base close to its new position, and the old base has no points inside $F$. So we add every $F_i$ to the base as soon as it has reached its final position. In the table the blocks in the base are underlined.

\begin{proof}[Proof of Lemma~\ref{lem:repeat}]
Let $m\ge1$, let $V$ be the ordered sum of $m$ copies $F_1,\dots,F_m$ of $\omega$ and of $D=\{t_1<\dots<t_m\}$, and let $F=F_1\cup\dots\cup F_m$. We order $K=\Q\times V$ lexicographically and call the sets $\{s\}\times V$ the \emph{rows}. By \ref{W:sub}, the word $(qp)^l$ is realized for every $l$. So by compactness and Ramsey's theorem there are $b$ and a copy $A$ of $H(K)$ such that over $b$ all parts $A(\{s\}\times F)$ have the colour $q$ and all parts $A(\{s\}\times D)$ have the colour $p$, and
\begin{equation}\label{eq:rows}
\tp(b,A(S\times V))=\tp(b,A(S'\times V))
\end{equation}
for all finite sets $S,S'\subseteq\Q$ of the same size. As in \eqref{eq:pairs}, this includes the entries that use several rows. We identify $V$ with the row $\{0\}\times V$. Let $J$ be the union of all other rows, and let $M=A(J)$.

\emph{Step 1. We have $b\ind_MA$.} By Fact~\ref{fact:ntp2}\ref{fact:dividing} it suffices to show that a formula $\varphi(y;u)$ that is satisfied by $b$, where $u$ is a finite tuple in $A$, does not divide over $M$. We choose rational numbers $\cdots<\rho_{-1}<\rho_0=0<\rho_1<\cdots$ in an interval around $0$ that contains no other $s$ for which $u$ uses the row $\{s\}\times V$. Let $u_i$ be the tuple that we obtain from $u$ if we replace the row $0$ by the row $\rho_i$. By \ref{H:move}, the sequence $(u_i)_{i\in\mathbb Z}$ is indiscernible. By \eqref{eq:rows}, $\varphi(b;u_i)$ holds for all $i$. Moreover, $u_i$ is a tuple in $M$ for $i\ne0$. So by Fact~\ref{fact:ntp2}\ref{fact:resilient}, $\varphi(y;u)$ does not divide over $\{u_i : i\ne0\}$, and hence not over $M$.

\emph{Step 2. The motion.} For $0\le k\le m$ let $K_k$ be the set $K$ with the old order, except that for $j\le k$ the point $t_j$ now lies directly before $F_j$. So in the step from $K_{k-1}$ to $K_k$ the point $t_k$ moves to the left over $F_k,\dots,F_m$. The orders on $J\cup D$ and on $J\cup F$ never change. Let $J_k=J\cup F_1\cup\dots\cup F_k$. By induction on $k\le m$ we find $b_k$ and a copy $A_k$ of $H(K_k)$ such that
\begin{enumerate}[label=(\alph*)]
\item\label{move:types} $(b_k,A_k(J\cup D))$ has the same type as $(b,A(J\cup D))$, and $(b_k,A_k(J\cup F))$ has the same type as $(b,A(J\cup F))$, and
\item\label{move:ind} $b_k\ind_{A_k(J_k)}A_k(J\cup D)\,A_k(J\cup F)$.
\end{enumerate}
For $k=m$, \ref{move:types} says that over $b_m$ the part $A_m(D)$ has the colour $p$ and $A_m(F)$ has the colour $q$. We choose a point in each $F_i$. In $K_m$ these points alternate with $t_1,\dots,t_m$. So by compactness, $p$ and $q$ can be mixed.

For $k=0$ we take $b_0=b$ and $A_0=A$, and \ref{move:ind} holds by Step~1. Let $k\ge1$, and suppose that we have $b_{k-1}$ and $A_{k-1}$. We put $N=A_{k-1}(J_{k-1})$, $a=A_{k-1}(J\cup D)$ and $e=A_{k-1}(J\cup F)$. The orders $K_{k-1}$ and $K_k$ agree on $J_{k-1}\cup D$, because $t_k$ passes only points of $F_k\cup\dots\cup F_m$. So by \ref{H:extend} there is a copy $A_k$ of $H(K_k)$ with $A_k(J_{k-1}\cup D)=A_{k-1}(J_{k-1}\cup D)$. Let $e'=A_k(J\cup F)$. Then $e\equiv_Ne'$ by \ref{H:move}. We claim that $a\ind_Ne'$, the first alternative in Fact~\ref{fact:ntp2}\ref{fact:amalgamation}. Then we can apply this fact over $N$ with $c=b_{k-1}$, because \ref{move:ind} for $k-1$ says that $b_{k-1}\ind_Nae$. We obtain $b_k$ with
\[
b_k\ind_Nae',\qquad b_ka\equiv_Nb_{k-1}a\qquad\text{and}\qquad b_ke'\equiv_Nb_{k-1}e .
\]
The last two relations give \ref{move:types}. The first one gives \ref{move:ind}, as $N\subseteq A_k(J_k)\subseteq e'$.

To prove the claim, we show that $\tp(a/Ne')$ is finitely satisfiable in $N$. Let $\theta(x;e_0,n_0)$ be a formula that is satisfied by a finite part $a_0$ of $a$, where $e_0$ and $n_0$ are finite tuples in $e'$ and $N$, and let $S\subseteq J\cup F$ be a finite set such that $a_0,e_0,n_0$ use only indices in $S\cup D$. We replace the points $t_j$ by points $t_j'$ of $J_{k-1}$ that, in the order $K_k$, have the same relative order as the points $t_j$, both among themselves and with respect to $S$. For $j\le k$ the point $t_j$ lies directly after $F_{j-1}$, or after the rows on the left of $V$ if $j=1$. We choose $t_j'$ in $F_{j-1}$, or in these rows, on the right of all points of $S$ there. The points $t_{k+1},\dots,t_m$ form a final segment of the row $V$, directly before the rows on its right. We choose $t_{k+1}'<\dots<t_m'$ in these rows on the left of all points of $S$ there. This is possible, because $F_{j-1}$ has no last element and the row $0$ has no neighbours. If we replace every index $t_j$ in $a_0$ by $t_j'$, then we obtain a tuple $a_0'$ in $N$, and $\theta(a_0';e_0,n_0)$ holds by \ref{H:move}.
\end{proof}

This also completes the proof of Proposition~\ref{prop:cycles}. Together with the known direction at the beginning of Section~\ref{sec:finite} it proves Theorem~\ref{thm:B}.

\section{Consequences and questions}\label{sec:questions}

\subsection{Closed walks of all large lengths}\label{sub:average}

By Theorem~\ref{thm:B}, an NTP$_2$ theory that is not simple has $\mathrm{SOP}_n$ for every $n\ge3$, but the formula may depend on $n$. In the theory of Section~\ref{sec:extension} it has to depend on $n$.

\begin{proposition}\label{prop:average}
Let $T$ be the theory of Proposition~\ref{prop:theory}, and let $\varphi(x;y;z)$ be a formula in which $x$ and $y$ have the same length. Then there is a number $n_0$ such that for every tuple $c$ in $\M$ the following holds. If $\varphi(x;y;c)$ has an infinite forward chain, then it has a closed walk of length $n$ for every $n\ge n_0$.
\end{proposition}

The idea is to put $n$ members of the chain on a circle and to take the average over the $n$ rotations. In $n-1$ of the $n$ rotations two given neighbours are in the right order. So their distribution is changed by at most $\frac1n$, and such an error is allowed if we add arrows between neighbours. This is possible because $\varphi$ mentions only finitely many functions.

\begin{proof}
We may assume that $\varphi$ is quantifier-free. Let $l$ be the largest precision of a relation symbol in $\varphi$, or $l=1$ if there is none, and let $J$ be the finite set of all $j$ for which $f_j$ occurs in $\varphi$. By Ramsey's theorem and compactness we may assume that the chain is a sequence $(a_i)_{i<\omega}$ that is indiscernible over $c$. If all $a_i$ are equal, then there are closed walks of all lengths. So we assume that they are pairwise distinct. Let $C$ be the intersection of all $\gen{a_i,c}$. By Lemma~\ref{lem:common}, applied to the tuples $(a_i,c)$, any two of the sets $\gen{a_i,c}$ meet exactly in $C$, and the canonical maps between them fix all elements of $C$.

We consider the values at $(a_i,c)$ of all terms that occur in $\varphi$, including all subterms and all variables, where we do not distinguish between $x$ and $y$. Let $D$ be the set of these values that belong to $C$, and let $X_i$ be the set of the others. Then $D$ does not depend on $i$, the sets $X_i$ are pairwise disjoint, and the canonical maps send $X_i$ to $X_j$. Let $m$ be the number of elements of $D\cup X_i$, let $N=\abs J+3m$, and let $n_0\ge3$ be so large that $\frac1{n_0}\le2^{-N-1}r_l$. Since $m$ is at most the number of the terms that we consider, we can choose $n_0$ such that it depends only on $\varphi$. Let $n\ge n_0$.

\emph{The random order.} Let $W=C\cup X_0\cup\dots\cup X_{n-1}$. For every $s<n$ there is a permutation of $W$ that fixes $C$ and is the canonical map from $X_i$ to $X_{i+s}$ for all $i$, where the indices are taken modulo $n$. Each of these $n$ permutations transports some random order on $W$ to the restriction of $\mu$. Let $\nu$ be the average of these $n$ random orders. Then $\nu$ and $\mu$ have the same restriction to $C\cup X_i$ for every $i$. We call $X_i$ and $X_{i+1}$ \emph{neighbours}, also for $i=n-1$. For all but one of the $n$ permutations, the images of $X_i$ and $X_{i+1}$ are $X_j$ and $X_{j+1}$ for some $j<n-1$. So the restriction of $\nu$ to $D\cup X_i\cup X_{i+1}$ has a distance of at most $\frac1n$ from the distribution of an \emph{increasing pair}, which the canonical bijection to $D\cup X_0\cup X_1$ transports to the restriction of~$\mu$.

\emph{The structure.} We construct a structure on $W$ that belongs to $\K$ and has the random order $\nu$. On $C$ it is the substructure of $\M$. We add the points of $X_0,X_1,\dots,X_{n-1}$ in this order, and inside of each $X_i$ we add $u$ before $v$ if there is an arrow of $\M$ from $v$ to $u$. For a point $v\in X_i$ let $U$ consist of $D$ and of all earlier points of $X_i$ and of its neighbours. So $\abs U\le3m$. We define the functions at $v$ such that
\begin{enumerate}[label=(F\arabic*)]
\item\label{av:J} for $j\in J$ the value $f_j(v)$ is the same as in $\M$ if this value belongs to $U$, and otherwise $f_j(v)=v$;
\item\label{av:cover} all elements of $U$ are among $f_1(v),\dots,f_N(v)$, and all functions $f_j$ map $v$ into $U\cup\{v\}$;
\item\label{av:first} if $f_j(v)=u\in U$ in $\M$ for some $j\le N$, then there is a $j'\le j$ with $f_{j'}(v)=u$ in the new structure.
\end{enumerate}
This is possible. Among the numbers $j\le N$ outside $J$ we keep, for every $u\in U$, the least one with $f_j(v)=u$ in $\M$ if there is one, and we use other numbers for the elements of $U$ that are still missing. For all remaining $j\notin J$ we put $f_j(v)=v$. All observations in $D\cup X_i$ keep the labels that they have in $\M$. Every observation of precision at most $l$ in $D\cup X_i\cup X_{i+1}$ that contains points of both neighbours gets the label that the corresponding observation in $D\cup X_0\cup X_1$ has in $\M$. For all other observations that are not contained in $C$ we choose labels for which they are accurate with respect to $\nu$.

\emph{The errors.} We apply Lemma~\ref{lem:member} whenever we add a point $v\in X_i$. Let $\alpha$ be an observation of precision $k$ that contains $v$ and otherwise only earlier points. There are four cases. The observations in the first case form the set $S_0$ of the lemma, and we check condition \ref{mem:margin} for them. For the others we check condition \ref{mem:small}: the error of $\alpha$ with respect to $\nu$ is at most $r_k+\frac12\varepsilon_\alpha$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{$\alpha$ is contained in $D\cup X_i$, has the source $v$ in $\M$, and has the same tolerance in the new structure as in $\M$.} The labels and tolerances of these observations and all labels in $D\cup X_i$ are the same as in $\M$, and $\nu$ agrees with $\mu$ on $D\cup X_i$. So \ref{mem:margin} holds.
\item \emph{$\alpha$ is another observation in $D\cup X_i$.} If $\alpha$ has the source $v$ in $\M$, then its tolerance has changed. By \ref{av:cover} and \ref{av:first} it has increased, and so $\varepsilon_\alpha$ is now at least twice as large as in $\M$. This gives \ref{mem:small}. Otherwise $\alpha$ has no source in $\M$, because no arrow of $\M$ leads to $v$ from $D$ or from an earlier point of $X_i$, and so $\alpha$ is accurate.
\item \emph{$\alpha$ is contained in $D\cup X_j\cup X_{j+1}$ for some $j$, contains points of both neighbours, and $k\le l$.} Then its label was copied from the corresponding observation in $D\cup X_0\cup X_1$. The latter has no source in $\M$, because $\gen{a_0,c}$ and $\gen{a_1,c}$ are closed under the functions, and hence it is accurate. So the error of $\alpha$ with respect to $\nu$ is at most $r_k+\frac1n$. By \ref{av:cover}, $\alpha$ has the source $v$ in the new structure, and $\varepsilon_\alpha\ge2^{-N}r_k$. Now \ref{mem:small} follows from the choice of $n_0$, because
\[
\frac1n\ \le\ 2^{-N-1}r_l\ \le\ 2^{-N-1}r_k\ \le\ \tfrac12\varepsilon_\alpha .
\]
\item \emph{All other observations} are accurate by the choice of their labels.
\end{enumerate}

\emph{Conclusion.} So $W$ belongs to $\K$. By Proposition~\ref{prop:theory} it is a substructure of a model of $T$. The tuple $c$ belongs to the substructure $C$ of $\M$. So it has the same quantifier-free type in this model as in $\M$, and hence the same type. By \ref{av:J} and the choice of the labels, the canonical bijection from $D\cup X_i\cup X_{i+1}$ to $D\cup X_0\cup X_1$ preserves the values of all terms in $\varphi$ and all labels that occur in $\varphi$. Hence $\varphi(a_i;a_{i+1};c)$ holds in the model for all $i<n$, where $a_n=a_0$. This is a closed walk of length $n$ for $\varphi(x;y;c)$ in the model. Since $c$ has the same type as in $\M$, there is such a closed walk in $\M$, too.
\end{proof}

\subsection{A question of Bailetti}\label{sub:bailetti}

Bailetti \cite{Ba1,Ba} studies a property that is stronger than TP$_2$. A formula $\varphi(x;y)$ is $\mathrm{PM}^{(2)}$ if for every finite graph with vertex set $V$ there are tuples $b_v$ for $v\in V$ such that $\{\varphi(x;b_v) : v\in W\}$ is consistent for every clique $W\subseteq V$, and $\{\varphi(x;b_v),\varphi(x;b_w)\}$ is inconsistent for all distinct $v,w\in V$ that are not adjacent; see \cite[Definition 2.4 and Proposition 2.5]{Ba}. Every such formula has TP$_2$. To see this, one takes the graph with vertex set $\{0,\dots,m-1\}^2$ in which two vertices are adjacent if and only if their first coordinates are different, and one uses compactness. A theory is $\mathrm{NPM}^{(2)}$ if no formula is $\mathrm{PM}^{(2)}$ in it. All $\mathrm{NSOP}_3$ theories are NSOP and $\mathrm{NPM}^{(2)}$, and Bailetti asks whether the converse is true \cite[Question 1.1]{Ba}. By Theorem~\ref{thm:A} and Proposition~\ref{prop:tree}, the answer is no.

\begin{corollary}
There is a theory that is NSOP and $\mathrm{NPM}^{(2)}$, but has $\mathrm{SOP}_3$.
\end{corollary}

Chernikov's example gives the same answer \cite{CSOP}. Bailetti remarks that a positive answer would imply that the classes $\mathrm{NSOP}_n$ with $n\ge3$ are equal for NTP$_2$ theories \cite[p.~2]{Ba}. This equality is true by Theorem~\ref{thm:B}, although the answer is negative.

The same observation concerns a statement in the thesis of Malliaris \cite{Ma}. For a formula $\rho(x;y)$ let $P_n(y_1,\dots,y_n)$ say that the formulas $\rho(x;y_1),\dots,\rho(x;y_n)$ have a common solution. These relations form the \emph{characteristic sequence} of $\rho$ \cite[Definition 2.2]{Ma}. Theorem 3.32 of the thesis states that every theory that is NSOP and has $\mathrm{SOP}_3$ has a formula $\rho$ and an infinite set $C$ with two properties: the graph on $C$ in which two different elements $c,d$ are adjacent if and only if $P_2(c,d)$ holds is a random graph, and on $C$ the sequence depends only on $P_2$, that is, finitely many formulas $\rho(x;c)$ with $c\in C$ have a common solution if any two of them have one \cite[Definition 2.1(7) and p.~118]{Ma}. These two properties cannot hold together in this generality. Every finite graph is an induced subgraph of a random graph, and so together they say that $\rho$ is $\mathrm{PM}^{(2)}$. But the theory of Theorem~\ref{thm:A} is NSOP, has $\mathrm{SOP}_3$ and is $\mathrm{NPM}^{(2)}$. This remark concerns only these two properties of the characteristic sequence.

\subsection{Two open questions}\label{sub:open}

The strict order property gives a formula that has an infinite forward chain and no closed walks. The converse is not true: Adler found an NSOP theory with a formula of this kind; see Khanaki's exposition \cite[Theorem 1.2]{Kh1}. This theory has TP$_2$ \cite[Theorem 1.3]{Kh2}.

\begin{question}\label{q:one}
Is there a complete NTP$_2$ and NSOP theory in which some formula has an infinite forward chain and no closed walks of any length?
\end{question}

Such a theory has $\mathrm{SOP}_3$, and so it is not simple. By Proposition~\ref{prop:average}, our example does not have such a formula. If the answer is no, then in every theory that is NTP$_2$ and NSOP each formula $R$ with an infinite forward chain has closed walks of all sufficiently large lengths. Indeed, let $R'(x;y)$ say that $R(x;y)$ holds and that there is a $z$ with $R(x;z)$ and $R(z;y)$. The members of the chain for $R$ with even indices form an infinite forward chain for $R'$. So $R'$ has a closed walk, say of length $m$. For $R$ we can go along each of its edges in one step or in two steps. If we go around the walk $k$ times, then we obtain closed walks for $R$ of all lengths from $km$ to $2km$. For $k=1,2,\dots$ these intervals cover all numbers $n\ge m$.

\begin{question}\label{q:categorical}
Is there a complete theory in a countable language that is countably categorical, NTP$_2$ and NSOP, but not simple?
\end{question}

The theory $T$ of Section~\ref{sec:extension} is not countably categorical, because $\mu(a<b)$ can be any number between $0$ and $1$, and so there are infinitely many types of pairs. No theory can be an example for both questions. Indeed, let $R$ be a formula with an infinite forward chain and without closed walks in a countably categorical theory in a countable language. For $m\ge1$ let $R_m(x;y)$ say that there is a walk from $x$ to $y$ with at least one and at most $m$ edges. By the theorem of Ryll-Nardzewski there are only finitely many formulas in these variables up to equivalence. Since $R_m$ implies $R_{m+1}$ for all $m$, it follows that the formulas $R_m$ are equivalent for all large $m$. They define the transitive closure of $R$. This is a strict partial order with an infinite chain, and so the theory has the strict order property.

An example for either question cannot be strong, because every strong theory that is NSOP is simple, by the theorem of Chernikov \cite{CSOP} in Subsection~\ref{sub:results}.

\appendix
\section{NTP$_2$ theories are resilient}\label{sec:resilience}

This appendix is a mathematical exposition of Chernikov's formal proof \cite{Res} of Fact~\ref{fact:ntp2}\ref{fact:resilient}. The theorem and the ideas are due to Chernikov. They come from the same manuscript as Chernikov's proof of Theorem~\ref{thm:B}; see the entries \cite{Res} and \cite{CSOP} in the bibliography.

\begin{theorem}[Chernikov]\label{thm:resilient}
Let $T$ be a complete NTP$_2$ theory, and let $\varphi(x;y)$ be a formula without parameters. Let $(e_i)_{i\in\mathbb Z}$ be an indiscernible sequence, and let $(f_j)_{j<\omega}$ be a sequence with $f_0=e_0$ that is indiscernible over $\{e_i : i\ne0\}$. If $\{\varphi(x;e_i) : i\in\mathbb Z\}$ is consistent, then so is $\{\varphi(x;f_j) : j<\omega\}$.
\end{theorem}

Fact~\ref{fact:ntp2}\ref{fact:resilient} follows, because a sequence which shows that $\varphi(x;u_0)$ divides over $\{u_i : i\ne0\}$ would contradict the theorem. (In \cite[Definition 4.8]{BYC} the second sequence is indexed by $\mathbb Z$. This is equivalent; see \cite[Remark 4.9(i)]{BYC}.)

We assume that the theorem is false for the formula $\varphi(x;y)$, and we show that $T$ has TP$_2$. Since $(f_j)_{j<\omega}$ is indiscernible, $\{\varphi(x;f_j) : j<\omega\}$ is $k$-inconsistent for some $k\ge2$. For a finite family $Y$ of tuples let $\Phi(x;Y)$ be the conjunction of the formulas $\varphi(x;y)$ for the members $y$ of $Y$. We call $Y$ \emph{$\varphi$-consistent} if $\Phi(x;Y)$ has a solution, and otherwise \emph{$\varphi$-inconsistent}. We need a criterion for TP$_2$. Let $[n]=\{0,\dots,n-1\}$. In the criterion, $r$ is a row of an array, $i$ is a column, and $q$ chooses a column in every row.

\begin{lemma}\label{lem:criterion}
Let $\theta(z;w)$ be a formula. Suppose that for all $n\ge2$ and $r\in[n]$ there are tuples $w_i=w_i^r$ for $i\in[n]$, and tuples $z_q=z_q^r$ for all maps $q\colon[n]\to[n]$, such that
\begin{enumerate}[label=(\alph*)]
\item\label{crit:row} the formulas $\theta(z;w_i)$ for $i\in[n]$ are pairwise inconsistent,
\item\label{crit:path} $\theta(z_q;w_{q(r)})$ holds for all $q$, and
\item\label{crit:type} the type of the whole family $(z_q^r)_q$ over $\varnothing$ does not depend on $r$.
\end{enumerate}
Then $\theta$ has TP$_2$.
\end{lemma}

\begin{proof}
Let $n\ge2$. By \ref{crit:type} we can apply an automorphism for every $r$ and assume that the whole family $(z_q)_q$ is the same for all $r$. In the array $(w_i^r)_{r,i\in[n]}$ the rows are $2$-inconsistent, and $z_q$ satisfies $\theta(z;w_{q(r)}^r)$ for all $r$. Now we use compactness.
\end{proof}

\emph{The plan.} In Step~1 we construct pairs $(a_s,b_s)$ for all points $s$ of $\Q^2$. For points with different coordinates, finitely many $a_s$ are always $\varphi$-consistent, but $N$ of the tuples $b_s$ never are. The two coordinates of $s$, its \emph{time} and its \emph{position}, have different tasks. The time controls when we may replace $a_s$ by $b_s$: this is possible over all pairs with an earlier time. The positions fix the type of a family of tuples $a_s$. So they give us families of the same type in all rows of an array, as in \ref{crit:type}. We use Lemma~\ref{lem:criterion} twice. In Step~3 we prove an exchange property by contradiction: if it fails, then the lemma gives TP$_2$. In Step~4 we use this property to construct the final array, to which we apply the lemma again.

\emph{Step 1. A system with two orders.} For $s=(t,u)\in\Q^2$ we call $t$ the \emph{time} and $u$ the \emph{position} of $s$. We say that $s'$ lies \emph{beyond} $s$ if both coordinates of $s'$ are greater than those of $s$. A finite set $S\subseteq\Q^2$ is \emph{generic} if its elements have different times and different positions. The \emph{pattern} of $S$ is its isomorphism type with the two orders, and a \emph{copy} of $S$ is a generic set with the same pattern. We compare families that are indexed by copies along the isomorphism between them. We claim that there are a number $N$ and pairs $(a_s,b_s)$ for $s\in\Q^2$ such that for all generic sets $S$
\begin{enumerate}[label=(\arabic*)]
\item\label{sys:pattern} the type of the family of all pairs $(a_s,b_s)$ with $s\in S$ depends only on the pattern of $S$, and in the order of the positions the tuples $a_s$ with $s\in S$ have the type of $(e_1,e_2,\dots,e_l)$, where $l$ is the size of $S$,
\item\label{sys:later} if $s\in S$ is later than all other elements of $S$, then $a_s$ and $b_s$ have the same type over the pairs $(a_{s'},b_{s'})$ with $s'\in S\setminus\{s\}$, and
\item\label{sys:incons} if $S$ has $N$ elements, then the family $(b_s)_{s\in S}$ is $\varphi$-inconsistent.
\end{enumerate}
So $(a_s)_{s\in S}$ is $\varphi$-consistent, and its type depends only on the positions.

First let $S$ be any finite set with two linear orders, called time and position. We go through the elements $s$ of $S$ in the order of time and construct infinite sequences $(a_s^j)_{j<\omega}$ such that the first members $a_s^0$ satisfy the second part of \ref{sys:pattern}, such that $\{\varphi(x;a_s^j) : j<\omega\}$ is $k$-inconsistent, and such that all $a_s^j$ with $j<\omega$ have the same type over the earlier sequences. When we come to $s$, some automorphism $\sigma$ maps the first members of the earlier sequences to tuples $e_i$, where $i<0$ if the position is on the left of $s$, and $i>0$ otherwise. All $f_j$ have the same type over $\{e_i : i\ne0\}$ as $e_0$, and by compactness we can prolong $(f_j)_{j<\omega}$ to an indiscernible sequence over this set that is longer than the number of types over the images of the earlier sequences. So infinitely many of its members have the same type over these images. Their preimages under $\sigma$ form the sequence for $s$.

Since $\varphi$ does not have TP$_2$, there is a number $N$ such that no $N\times N$ array has $k$-inconsistent rows and $\varphi$-consistent choices of one member from each row. By Ramsey's theorem there is an infinite set $C\subseteq\omega\setminus\{0\}$ such that for $s_1,\dots,s_N$ in $S$, in the order of time, and $j_1<\dots<j_N$ in $C$ it depends only on $s_1,\dots,s_N$ whether $a_{s_1}^{j_1},\dots,a_{s_N}^{j_N}$ are $\varphi$-consistent. Then they never are. Otherwise we choose sets $C_1<\dots<C_N$ of size $N$ in $C$, and the array of all $a_{s_i}^j$ with $j\in C_i$ contradicts the choice of $N$. We choose numbers $j(s)\in C$ that increase with the time of $s$, and we put $a_s=a_s^0$ and $b_s=a_s^{j(s)}$. Then \ref{sys:later}, \ref{sys:incons} and the second part of \ref{sys:pattern} hold.

For the first part of \ref{sys:pattern} we take $S=\{0,\dots,m-1\}^2$ with $m$ large. The time is ordered lexicographically with the first coordinate first, and the position with the second coordinate first. Let $\Delta$ be a finite set of formulas. We colour a set $c_1<\dots<c_{2l}$ of numbers below $m$ with the truth values of the formulas in $\Delta$ for the pairs with the indices $(c_i,c_{l+\pi(i)})$, $i\le l$, for all permutations $\pi$ of $\{1,\dots,l\}$. By Ramsey's theorem some large set is homogeneous for all $l$ up to a given bound. If $C_1$ is its first and $C_2$ its second half, then on generic subsets of $C_1\times C_2$ the truth values depend only on the pattern. Every finite subset of $\Q^2$ can be mapped into such a grid by order-preserving maps of the two coordinates. So the claim follows by compactness.

\emph{Step 2. The first failure.} Let $s_0,s_1,\dots$ be indices each of which lies beyond the previous one, and let $D_i=(b_{s_0},\dots,b_{s_{i-1}})$. We call an index \emph{free} for $i$ if $i=0$ or if it lies beyond $s_{i-1}$. For a generic set $S$ let $a_S$ be the family $(a_s)_{s\in S}$. Let $i$ be the largest number such that $D_i$ and $a_S$ are $\varphi$-consistent together for every generic set $S$ of free indices. This is true for $i=0$ by \ref{sys:pattern}, and it fails for $i=N$ by \ref{sys:incons} and for every larger $i$. So $i$ exists. Let $D=D_i$. From now on we use only free indices. We can add $s_0,\dots,s_{i-1}$ to every generic set $S$ of such indices. So the type of the pairs $(a_s,b_s)$ with $s\in S$ over $D$ still depends only on the pattern of $S$, and \ref{sys:later} still holds with $D$ in the base. (That the type of $a_S$ depends only on the positions will be used only over the empty set.) The first of the following statements holds by the choice of $i$. The second one holds because $i+1$ does not have the required property: we take $h=s_i$ and use that types over $D$ depend only on patterns.
\begin{enumerate}[label=(\Roman*)]
\item\label{sys:D} $D$ and $a_S$ are $\varphi$-consistent together for every generic set $S$.
\item\label{sys:H} There is a pattern $H$ such that $D$, $b_h$ and $a_S$ are $\varphi$-inconsistent together for all $h$ and all $S$ beyond $h$ with the pattern $H$.
\end{enumerate}
The pattern $H$ is not empty, because $a_h$ and $b_h$ have the same type over $D$.

\emph{Step 3. An exchange.} In Step~4 we shall have to move a family $a_U$ such that it becomes $\varphi$-inconsistent with $D$ and $a_h$, while certain other tuples $a_W$ stay fixed. The following claim makes this possible. Let $U\cup W\cup\{h\}$ be generic, where $U$ and $W$ are not empty. Suppose that in time $U$ is earlier than $W$ and $W$ is earlier than $h$, and that the position of $h$ is on the left of all positions in $U$. Let $U'$ be a copy of $U$ that lies beyond an index $h'$. We claim that there is an automorphism $\rho$ that fixes $D$ and $a_W$ (but not necessarily $a_h$) such that $(a_h,\rho(a_U))$ has the same type over $D$ as $(b_{h'},a_{U'})$.

It suffices to find a tuple $Z$ such that over $D$ the tuple $(Z,b_{h'})$ has the type of $(a_W,a_h)$ and $(Z,a_{U'})$ has the type of $(a_W,a_U)$. Then there are automorphisms $\sigma$ and $\tau$ that fix $D$ such that $\sigma$ maps $(Z,b_{h'})$ to $(a_W,a_h)$ and $\tau$ maps $(a_W,a_U)$ to $(Z,a_{U'})$. We take $\rho=\sigma\circ\tau$. Then $\rho(a_W)=\sigma(Z)=a_W$, and $\sigma$ maps $(b_{h'},a_{U'})$ to $(a_h,\rho(a_U))$.

Suppose that there is no such $Z$. Then by compactness there are formulas $\alpha(Z;y)$ and $\beta(Z;Y)$ over $D$, satisfied by $(a_W,a_h)$ and $(a_W,a_U)$, such that $\alpha(Z;b_{h'})\wedge\beta(Z;a_{U'})$ is inconsistent. We apply Lemma~\ref{lem:criterion} to $\theta=\alpha(Z;y)\wedge\beta(Z;Y)$, where $D$ becomes a part of $w$. Let $n\ge2$ and $r\in[n]$. We choose sets $U_i$, $W_q$ and indices $h_i$, all together generic, such that $U_i\cup W_q\cup\{h_i\}$ is a copy of $U\cup W\cup\{h\}$ whenever $q(r)=i$. In the order of time we take one group after the other for $i=0,\dots,n-1$. The $i$-th group consists of $U_i$, then of the sets $W_q$ with $q(r)=i$, one after the other, and then of $h_i$. For the positions, we replace every point of $U\cup W\cup\{h\}$ by a small interval that contains all its copies, and the order of the copies in the interval does not depend on $r$. Let $z_q=a_{W_q}$ and $w_i=(D,b_{h_i},a_{U_i})$. If $i<j$, then $U_j$ lies beyond $h_i$, and so $\alpha(Z;b_{h_i})\wedge\beta(Z;a_{U_j})$ is inconsistent. This gives \ref{crit:row}. If $q(r)=i$, then $\beta(z_q;a_{U_i})$ and $\alpha(z_q;a_{h_i})$ hold. Since $h_i$ is later than $W_q$, also $\alpha(z_q;b_{h_i})$ holds by \ref{sys:later}. This gives \ref{crit:path}. Finally, the type of the family $(z_q)_q$ depends only on the positions, and not on $r$. This is \ref{crit:type}. So $\theta$ has TP$_2$, a contradiction.

\emph{Step 4. The final array.} Let $Z$ be a family of variables for $a_S$, where $S$ has the pattern $H$, and let $d$ be a family of variables for $D$. We show that the formula
\[
\theta(Z;d,y,c)=\Phi(c;Z)\wedge\neg\exists x\,\bigl(\Phi(x;d)\wedge\varphi(x;y)\wedge\Phi(x;Z)\bigr)
\]
has TP$_2$. It says that $Z$ is $\varphi$-consistent, with the solution $c$, but not together with $d$ and $y$. Let $n\ge2$ and $r\in[n]$. We choose indices $h_0,\dots,h_{n-1}$ and sets $S_q$ with the pattern $H$ for all $q$, all together generic. The positions increase from $h_0$ to $h_{n-1}$, and then come the sets $S_q$, in an order that does not depend on $r$. Let $U_i$ be the union of all $S_q$ with $q(r)=i$. In the order of time we take $U_{n-1},\dots,U_0,h_{n-1},\dots,h_0$.

We treat $i=0,\dots,n-1$ one after the other. In stage $i$ we use Step~3 to move $a_{U_i}$ such that every family $a_{S_q}$ with $q(r)=i$ becomes $\varphi$-inconsistent with $D$ and $a_{h_i}$. We must not change the images of the families $a_{U_j}$ that have been treated before, and the tuples $a_{h_j}$ that have not been treated yet have to stay fixed. So let $W_i$ be the union of all $U_j$ with $j<i$ and all $\{h_j\}$ with $j>i$. It is not empty, because $n\ge2$. In time $W_i$ lies between $U_i$ and $h_i$, and the position of $h_i$ is on the left of all positions in $U_i$. For example, if $n=3$ and $i=1$, then the order of time is $U_2,U_1,U_0,h_2,h_1,h_0$, and $W_1=U_0\cup\{h_2\}$ lies between $U_1$ and $h_1$. The positions begin with $h_0,h_1,h_2$, and all sets $S_q$ follow.

We construct automorphisms $\sigma_0,\dots,\sigma_n$ that fix $D$, where $\sigma_i$ also fixes all $a_{h_j}$ with $j\ge i$. Let $\sigma_0$ be the identity. If we have $\sigma_i$, then by Step~3 there is an automorphism $\rho_i$ that fixes $D$ and $a_{W_i}$ such that $(a_{h_i},\rho_i(a_{U_i}))$ has the same type over $D$ as $(b_{h'},a_{U'})$ for a copy $U'$ of $U_i$ beyond an index $h'$. We put $\sigma_{i+1}=\sigma_i\circ\rho_i$. Since $\rho_i$ fixes $a_{W_i}$, the automorphism $\sigma_{i+1}$ fixes $a_{h_j}$ for $j>i$, and it agrees with $\sigma_i$ on $a_{U_j}$ for $j<i$. For every $i<n$ this gives two statements about the images in stage $i$.
\begin{enumerate}[label=(\Alph*)]
\item\label{sys:no} If $q(r)=i$, then $D$, $a_{h_i}$ and $\sigma_{i+1}(a_{S_q})$ are $\varphi$-inconsistent together.
\item\label{sys:yes} Some tuple $c_i$ satisfies $\Phi(x;D)$, all $\Phi(x;\sigma_{i+1}(a_{S_q}))$, and $\varphi(x;a_{h_j})$ for all $j>i$.
\end{enumerate}
For \ref{sys:no} we note that $D$, $a_{h_i}$ and $\rho_i(a_{S_q})$ are $\varphi$-inconsistent together by \ref{sys:H}, and we apply $\sigma_i$, which fixes $D$ and $a_{h_i}$. For \ref{sys:yes} we note that $D$, all $a_{S_q}$ and all $a_{h_j}$ with $j>i$ are $\varphi$-consistent together by \ref{sys:D}, and we apply $\sigma_{i+1}$, which fixes $D$ and these $a_{h_j}$.

Let $z_q=\sigma_n(a_{S_q})$ and $w_i=(D,a_{h_i},c_i)$. We check the conditions of Lemma~\ref{lem:criterion}. If $q(r)=i$, then the image of $a_{S_q}$ does not change after stage $i$. So $z_q=\sigma_{i+1}(a_{S_q})$, and $\theta(z_q;w_i)$ holds by \ref{sys:no} and \ref{sys:yes}. This gives \ref{crit:path}. For \ref{crit:row} let $i<j$, and suppose that $Z$ satisfies $\theta(Z;w_i)$ and $\theta(Z;w_j)$. By the first formula, $c_i$ satisfies $\Phi(x;Z)$. By \ref{sys:yes} it also satisfies $\Phi(x;D)$ and $\varphi(x;a_{h_j})$. This contradicts the second formula. Finally, the family $(z_q)_q$ has the same type as $(a_{S_q})_q$, and this type depends only on the positions. This gives \ref{crit:type}. So $\theta$ has TP$_2$. This contradiction proves Theorem~\ref{thm:resilient}.

\end{document}